\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[letterpaper,left=1.07in,right=1.07in,top=1.01in,bottom=1in,headheight=21pt,headsep=14pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,array,xcolor,fancyhdr,titlesec,tikz,fancyvrb}
\usepackage{lmodern,mathpazo}
\usepackage[scaled=.9]{helvet}
\usepackage[expansion=false]{microtype}
\usepackage{caption,needspace,placeins}
\usepackage{hyperref}
\usepackage{hyperxmp}
\input{glyphtounicode}
\usepackage{bookmark}
\definecolor{ink}{HTML}{102D43}
\definecolor{sea}{HTML}{006D68}
\definecolor{slate}{HTML}{405867}
\definecolor{rust}{HTML}{A14222}
\definecolor{linegray}{HTML}{C6D4D7}
\definecolor{wash}{HTML}{EDF5F4}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={Who Pays for Additional Capacity in MISO?},
pdfauthor={Justin Candler},pdfsubject={Capacity auctions, investment and cost recovery. Preprint 5.1, 23 December 2026},
keeppdfinfo=true,pdfcopyright={Copyright 2026 Justin Candler. Paper and documentation licensed under CC BY 4.0.},
pdfdoi={10.5281/zenodo.25557875},pdflicenseurl={https://creativecommons.org/licenses/by/4.0/},pdfkeywords={MISO, capacity auctions, cost recovery, large loads, resource adequacy, Lean 4},
pdflang={en-US},pdfversionid={5.1},pdfpublisher={Nous Research \& Technologies},
pdfcreationdate={D:20261223120000Z},pdfmoddate={D:20261223120000Z},pdfdisplaydoctitle=true}
\renewcommand{\headrule}{\hbox to\headwidth{\color{linegray}\leaders\hrule height .4pt\hfill}}
\newcommand{\running}{\sffamily\fontsize{8.6}{10}\selectfont\color{slate}}
\titleformat{\section}{\color{ink}\fontsize{16}{19}\selectfont\bfseries}{\textcolor{sea}{\thesection}}{.58em}{}
\titleformat{\subsection}{\sffamily\bfseries\color{ink}\fontsize{11.1}{13.6}\selectfont}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{16pt plus 4pt minus 3pt}{5pt}
\titlespacing*{\subsection}{0pt}{11pt plus 3pt minus 3pt}{4pt}
\newcommand{\note}[1]{\par\vspace{2pt}\noindent{\fontsize{9.2}{11.2}\selectfont\color{slate}#1\par}}
\newcommand{\id}[1]{{\small\texttt{#1}}}
\newcommand{\pro}[1]{\par\noindent\textit{#1.}\enspace}
\newcommand{\refline}[2]{\par\addvspace{4.5pt}\interlinepenalty=10000\relax\begingroup\hangindent=2.9em\hangafter=1\noindent\makebox[2.9em][l]{\hypertarget{src:#1}{\textbf{\color{sea}[#1]}}}#2\par\endgroup}

\newcommand{\citem}[1]{\hyperlink{src:#1}{[#1]}}
\newcommand{\LQ}{\ensuremath{\le}}
\newcommand{\AND}{\ensuremath{\wedge}}

\newcommand{\EX}{\ensuremath{\exists}}
\newcommand{\ALL}{\ensuremath{\forall}}
\newcommand{\IFF}{\ensuremath{\leftrightarrow}}
\newcommand{\IMP}{\ensuremath{\rightarrow}}
\newcommand{\rkey}[1]{\hyperlink{src:#1}{#1}}
\newcommand{\mainfoot}{\running Additional capacity in MISO\enspace $\cdot$\enspace Candler\enspace $\cdot$\enspace v5.1\enspace $\cdot$\enspace \href{https://doi.org/10.5281/zenodo.25557875}{10.5281/zenodo.25557875}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrule}{}\fancyfoot[L]{\mainfoot}\fancyfoot[R]{\running\thepage}}
\newcommand{\tocrow}[1]{\noindent\hyperref[#1]{\makebox[1.9em][l]{\bfseries\color{sea}\ref*{#1}}\textcolor{ink}{\nameref*{#1}}\hfill{\bfseries\color{sea}\pageref*{#1}}}\par}
\newcommand{\tocsub}[1]{\par\addvspace{6pt}\noindent{\sffamily\bfseries\fontsize{8.7}{10.3}\selectfont\color{slate}#1}\par\vspace{1pt}}
\newcommand{\editiondate}{23 December 2026}
\begin{document}
\thispagestyle{first}
\pdfbookmark[0]{Who Pays for Additional Capacity in MISO?}{title}
\noindent{\sffamily\small\bfseries\color{sea}NOUS RESEARCH \& TECHNOLOGIES}
\hfill{\sffamily\small\color{slate}Preprint 5.1\enspace $\cdot$\enspace \editiondate}\par
\vspace{11pt}
\noindent{\bfseries\color{ink}\fontsize{21.6}{25}\selectfont \mbox{Who Pays for Additional Capacity in MISO?}\par}
\vspace{2pt}
\noindent{\large\itshape\color{slate}Large loads, competing investments and the cost of reliable service\par}
\vspace{7pt}
\noindent{\large Justin Candler}\hfill{\sffamily\small\href{https://orcid.org/0009-0000-8579-5495}{ORCID 0009-0000-8579-5495}}\par
\vspace{8pt}{\color{sea}\hrule height .7pt}\vspace{8pt}
\begingroup\fontsize{10.3}{13.3}\selectfont
\noindent\textbf{Abstract.}
Can a capacity auction give a large customer more weight without raising costs for existing customers? We reconstruct eight seasonal auctions of the Midcontinent Independent System Operator (MISO) and model a proposed pricing rule for a hypothetical 500~MW campus. In the central example, the campus secures 500~MW under either rule. If both developers can obtain equipment, the same 500~MW plant enters under each rule. If the smaller developer has first refusal on the only delivery slot, a higher valuation of campus demand makes a 100~MW project profitable and displaces the larger plant. Requiring the full campus award in every feasible outcome removes this effect. We prove that a voluntary surcharge is feasible exactly when the lowest charge protecting existing buyers makes staying at least as attractive as each available alternative. If other northern buyers fund the winning project's cost advantage and have no additional hedges, the minimum annual surcharge is \$6.42 million relative to ordinary service or \$23.92 million relative to no campus. Hedging half the residual volume reduces the first minimum to zero. The public records do not establish whether the campus would pay either charge.\par
\endgroup
\vspace{7pt}
\noindent{\sffamily\small\textbf{\color{slate}Keywords}\enspace Capacity auctions, investment, cost recovery, resource adequacy, Lean 4}\par
\vspace{11pt}{\color{linegray}\hrule}\vspace{7pt}
\pdfbookmark[1]{Contents}{toc}
\phantomsection\label{contents}
\noindent{\fontsize{16}{18}\selectfont\bfseries\color{ink}Contents}\hfill{\sffamily\footnotesize\color{slate}PAGE}\par
\begingroup\setlength{\parskip}{1.1pt}\fontsize{10.9}{14.1}\selectfont
\tocsub{ARTICLE}
\tocrow{sec:intro}
\tocrow{sec:measurement}
\tocrow{sec:entry}
\tocrow{sec:pay}
\tocrow{sec:risk}
\tocrow{sec:conclusion}
\tocsub{TECHNICAL APPENDICES}
\tocrow{app:market}
\tocrow{app:investment}
\tocrow{app:choices}
\tocrow{app:bills}
\tocrow{app:risk}
\tocrow{app:lean}
\medskip{\color{linegray}\hrule}\medskip
\noindent\hyperref[biblio]{\textcolor{ink}{References}\hfill\textbf{\pageref*{biblio}}}\par
\noindent\hyperref[pub]{\textcolor{ink}{Citation, proof files and replication materials}\hfill\textbf{\pageref*{pub}}}\par
\endgroup
\clearpage
\section{Introduction}\label{sec:intro}

A system operator considering a new data center might ask the developer to bring enough generation to serve it. Suppose the developer agrees, produces a contract for 500~MW and accepts the entire cost. Existing customers could still be worse off. If another project would have used the same equipment to supply the grid, the relevant question is what the system gained by assigning the equipment to the data center. The contract alone cannot answer it.

A proposal to give large customers a separate demand curve in a capacity auction poses the same problem in a less visible form. A separate curve lets the operator assign a higher value to capacity for a particular customer. That changes the revenues available to prospective suppliers, including firms that would otherwise have stayed out. When those firms compete for a scarce delivery opportunity, the increased revenue can change \emph{which} plant gets built. The customer may secure its full requirement either way.

We reconstruct MISO's seasonal Planning Resource Auction (PRA) and compare three outcomes. Without the additional campus, neither candidate plant is built. Ordinary service induces a 500~MW plant. Under differentiated pricing, a smaller developer with first refusal takes the only available slot and builds 100~MW. Measured against the world without the campus, the result is an increase of 100~MW. Measured against ordinary service for that campus, the pricing change reduces new construction by 400~MW.

The example assumes a particular delivery right, project costs and service terms. Its prevalence is unknown. The result disappears if both developers can obtain equipment independently or if the site must receive 500~MW under every feasible supply configuration. Each assumption suggests a different question for the operator to investigate.

\subsection{Service priority and investment}
The economic case for differentiation begins with the product being sold. A customer willing to accept interruption can choose a different service priority from one that needs firm supply. Chao and Wilson \citem{1} show how such a menu can reveal the value of capacity. Joskow and Tirole \citem{2} explain how rationing rules and wholesale price limits shape incentives to invest. Administrative weights alone reveal little about the value a customer places on an earlier connection, a firm import right or protection during an outage.

A second literature asks how the shape of a capacity demand curve changes investment over time. Hobbs et al.\ \citem{3} and Brown \citem{4} describe channels through which demand design can affect entry and market power. Under tight equipment supply, a policy can also divert investment between buyers. Liu and Mays \citem{5} find that an own-capacity requirement can shift procurement or displace investment elsewhere, depending on supply conditions and price limits. Our question concerns the customers who must pay after that investment decision. We ask when a voluntary tariff can cover the required receipts while keeping their payments below an agreed ceiling.

The order of procurement also matters. Monitoring Analytics' proposed backstop auction for PJM Interconnection \citem{6} would serve ordinary demand first and then procure long-term commitments for qualifying data centers. A second auction would draw on the supply left after the first. We study simultaneous clearing, where both groups can draw on the same offers. In MISO, the distinction between cost recovery and physical service also appears in the operator's November 2026 filing summary, which describes both agreements for recovering costs and studies of co-located generation \citem{7}. The differentiated curve examined here is our experiment.

\section{Measuring the effect of a pricing rule}
\label{sec:measurement}
Consider three states, denoted by $X$ for the historical demand schedule without the additional site, $O$ for ordinary service to that site and $D$ for differentiated service. We keep every load already reflected in the published schedule. We do not attempt to identify or remove an existing data center. For any consistently defined outcome $Y$,
\begin{equation}\label{eq:compare}
 Y_D-Y_X=\underbrace{(Y_O-Y_X)}_{\text{adding the site}}+
           \underbrace{(Y_D-Y_O)}_{\text{changing the pricing rule}} .
\end{equation}
A regulator evaluating the full cost of connecting the site needs the left side. A market designer deciding whether to change the pricing rule needs the last term. The distinction applies to payments and interruptions as well as to capacity.

There are two ways for the last term to vanish. First, suppose each step of an existing demand schedule is divided between two groups at the same value. If both groups face the same feasible supply and transmission limits, any original allocation can be split in proportion to the step widths. Any split allocation can be recombined at the same value. The set of optimal aggregate outcomes is unchanged, even in the presence of ties. Payments can still change if the settlement rule changes.

Second, suppose the operator adds an obligation of exactly 500~MW in every feasible summer clearing. Increasing its value from \$430 to \$530 per MW-day adds \$50,000 per day to every feasible objective. The ranking of outcomes and the marginal incentives for entry are unchanged under the modeled settlement. For differentiation to affect entry through this channel, the quantity must be able to vary somewhere in the developers' choice set.

\subsection{Reconstructing the seasonal auctions}
We use the four seasons in each of the planning years beginning in June 2025 and June 2026 [\rkey{8}, \rkey{9}, \rkey{10}, \rkey{11}]. The public files provide 8,739 and 10,336 offer segments, respectively. We combine these with the fixed resource plans and the regional demand schedules, subject to local capacity limits in ten zones and a transfer constraint between North/Central and South. The allocation of individual external resources is unavailable. For 2026/27 we estimate the northern fraction from the corresponding 2025/26 season. Appendix~\ref{app:market} describes the optimization and the treatment of ties.

The most informative test replaces the offers and fixed plans with those available one year earlier. Table~\ref{t3} shows the effect. With the actual offers and fixed plans known, the mean absolute price error is \$0.175 per MW-day. Replacing only the supply inputs raises the error to \$168.751, considerably worse than simply repeating the prior prices. The historical fit depends heavily on knowing the supply available at auction.

\begin{table}[!htbp]
\small\caption{How well the model reproduces the 2026/27 auction}\label{t3}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrr@{}}\toprule
Supply&Local inputs&Price&System MW&Transfer MW\\\midrule
\multicolumn{2}{l}{Prior outcomes repeated}&92.232&2,869.60&1,835.53\\
Prior&Prior&158.811&2,598.46&839.15\\
Prior&Current&168.751&2,598.46&839.22\\
Current&Prior&1.085&6.21&17.11\\
Current&Current&0.175&0.06&17.11\\\bottomrule
\end{tabular*}
\note{Prices are dollars per MW-day, averaged equally across ten zones and four seasons. System and transfer errors average four seasonal absolute differences. The current supply rows use post-auction data.}
\end{table}

This failure limits the interpretation of every investment calculation that follows. We can ask which combinations of costs and commitments would change a decision under specified offers. The available transition between two planning years gives little basis for estimating the probability of those combinations. Even a close fit to annual auction prices would leave the duration of the revenue stream uncertain.

\subsection{The difference between an award and new supply}
A separate experiment with the historical demand curve illustrates the attribution problem. Here we raise the value of one tenth of existing northern demand by \$100 per MW-day. With no new summer offer, the northern price rises by \$10.40 while total summer procurement is unchanged. With an additional Zone 4 offer of 500~MW at an ask of \$430, the increase in procurement lies between 52.50 and 53.55~MW under the original transfer limit. Increasing that limit by 500~MW changes the result again. The entrant receives nothing, yet existing suppliers provide an additional 95.30~MW.

These comparisons use \$430 as a \emph{supplier's ask}. In the new-campus experiment it is the \emph{buyer's administrative value}. The difference matters. The former is a deliberately high offer whose eligibility is uncertain. The next section uses a summer supply offer of \$36.26, the highest released Zone 4 offer in the relevant data. A profitable investment still has to cover its annual cost after the auction clears.

\section{Competition for the right to build}
\label{sec:entry}
We now add the campus to Zone 4. It can receive up to 500 credited MW in summer and must obtain 500~MW in each other season. In summer the ordinary rule assigns \$430 per MW-day to the campus block and the differentiated rule assigns \$530. If the summer award falls short, the site must arrange other supply or accept reduced service. Both values are assumptions about procurement. The published data contain no such customer bid.

Developer A can build 500~MW and developer B can build 100~MW. Both offer at \$36.26 per MW-day in summer and zero otherwise. Both have full seasonal credit in the example. Each developer decides whether to build before the auction, anticipates the clearing that its decision would produce and earns zero if it stays out. Other suppliers' offers remain fixed. The developers face the same Zone 4 annual net cost of new entry of \$79,645.02 per credited MW \citem{10}. We assume additional cost advantages of \$35,000 for A and \$31,000 for B per credited MW-year. We chose these values to locate a change in investment. They are additional to the energy and ancillary service margins already included in the net benchmark.

For a set $m$ of projects built, write $a_{is}(m)$ for project $i$'s award in season $s$, $P_{is}(m)$ for its zonal price, $n_s$ for the number of days and $X_i$ for its accredited summer capacity. Its annual margin per summer MW is
\begin{equation}\label{eq:profit}
 \pi_i(m)=\frac{\sum_s n_s P_{is}(m)a_{is}(m)}{X_i}+u_i-N_i ,
\end{equation}
where $u_i$ is the additional advantage and $N_i$ the net cost benchmark. For now the same conditions recur over twenty years. Table~\ref{t24} reports what each developer would earn alone and with its rival.

\begin{table}[!htbp]
\small\caption{Annual margin per credited MW for each developer (dollars)}\label{t24}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}\toprule
Service&A alone&B alone&A with B&B with A\\\midrule
No added site&$-3,405$&$-3,423$&$-4,197$&$-8,197$\\
Ordinary&$+1,452$&$-1,829$&$+577$&$-3,423$\\
Differentiated&$+1,452$&$+1,262$&$+577$&$-3,423$\\\bottomrule
\end{tabular*}
\note{Each cell uses the prices after entry in its own column. Returns repeat for 20 years here. Staying out earns zero. The last two columns describe the same joint clearing from the two developer perspectives.}
\end{table}

\subsection{Why the unbuilt plant matters}
With independent access, A earns a positive margin even if B enters. B loses money if A enters. A therefore builds alone under either service rule. In the absence of the campus both developers lose money even when they build alone. The entire 500~MW increase in construction is attributable to offering ordinary service.

Now suppose that the two developers need the same delivery slot. It can support either project, cannot be divided, and B has first refusal. B declines the slot when it would lose \$1,829 per MW-year on its own. A then builds. Under differentiation B would earn \$1,262 per MW-year on its own. It takes the slot, preventing A from building. Table~\ref{t26} follows the resulting quantities and payments through the three states.

\begin{table}[!htbp]
\small\caption{Market outcomes when the smaller developer has first refusal}\label{t26}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}\toprule
Outcome & No site & Ordinary & Differentiated\\\midrule
New construction, MW&0&500&100\\
Summer system MW&142,374.3&142,874.3&142,474.3\\
Summer site award, MW&0&500&500\\
Summer price, \$/MW-day&424.70&424.70&463.60\\
Site capacity purchases, \$m/year&0&23.048&24.954\\
Other buyer account, \$m/year&447.147&447.147&467.968\\
Value of cost advantage, \$m/year&0&17.500&3.100\\\bottomrule
\end{tabular*}}
\note{Annual payments in millions of dollars. The other buyers' account excludes the site's awards, fixed plans and self-schedules. The last row values the assumed cost advantage. Add it to the account only when these buyers finance it.}
\end{table}

Why does the higher valuation change anything if the site receives all 500~MW either way? Consider the outcome that never occurs under ordinary service. If B alone built, the site would obtain just 155.07--156.11~MW at a clearing price of \$430. Under differentiation the same plant can sell into a market that clears the full campus block at \$463.60. This change in B's opportunity is enough to make B enter. A alone would support the full block at \$424.70 under either rule.

The distinction is consequential for a firm-service proposal. Requiring the full block in every candidate outcome rules out precisely the partial-service alternative that changes B's decision. That is why the fixed-quantity control in Section~\ref{sec:measurement} leaves both developers' incentives unchanged. It is also why an operator cannot infer the effect of the rule by examining only the awards that ultimately clear.

The construction change of $-400$ MW coincides with the summer procurement change in this example. In fall, winter and spring, the corresponding changes in system procurement are only $-15.80$, $-56.27$ and $-90.39$ MW. Other resources absorb part of the adjustment. Construction, seasonal procurement and physical service require separate measurements.

\subsection{Transferable rights and competing explanations}
The owner of the larger project might offer to buy the slot. Denote A's and B's total annual profits when each builds alone by $a$ and $b$. If B can earn $b\ge0$, a transfer at price $t$ with an annual transaction cost $f\ge0$ paid by A benefits both developers strictly when $b<t<a-f$. Such a price exists precisely when $a>b+f$. We assume that a mutually beneficial sale occurs and that B retains the right in a tie. If B would make a loss, A can take the unused slot without payment.

In the example, A earns about \$726,000 a year and B earns \$126,000 under differentiation. With no transfer cost, A buys the right. A transfer cost of \$600,000 a year exhausts the joint gain of about \$599,516. But if B's advantage is \$38,000 per MW-year, B sells under ordinary service and keeps the slot under differentiation. Figure~\ref{f6} shows how trading shifts the interval in which the smaller plant replaces the larger one. The project with the greater private surplus can be the one that supplies fewer MW.

\begin{figure}[!htbp]
\small\caption{Where a higher campus valuation replaces the 500~MW plant with 100~MW}\label{f6}
\centering
\begin{tikzpicture}[x=.65cm,y=.77cm,font=\sffamily\small]
\foreach \q in {28,30,32,34,36,38,40,42}{
\draw[linegray] (\q,0)--(\q,2.6);
\node[below,slate] at (\q,0){\q};}
\node[anchor=east,ink] at (27.5,2){First refusal only};
\node[anchor=east,ink] at (27.5,1){Costless trade};
\foreach \xx/\yy/\v/\col in {29.73756/32.82876/2/rust,36.99516/40.08636/1/sea}{
\draw[\col,line width=4pt] (\xx,\v)--(\yy,\v);
\fill[\col] (\xx,\v) circle (2.6pt);
\draw[fill=white,draw=\col,line width=1pt] (\yy,\v) circle (2.6pt);}
\node[slate] at (35,-.96){B's annual advantage (thousands of dollars per credited MW)};
\end{tikzpicture}
\par
\note{A solid endpoint is included. Without trade the range is \$29,737.56 to \$32,828.76 per MW-year. Costless trade shifts both endpoints up by A's annual profit divided by B's 100~MW, to \$36,995.16 and \$40,086.36.}
\end{figure}

To see how much turns on the choice of parameters, we vary B's location and size, seasonal credit, external supply allocation and both developers' cost advantages. The resulting 480 designs concentrate on values close to investment thresholds. We enumerate every stable pair of entry decisions, retaining indifference. A construction increase is unambiguous only when the smallest new outcome exceeds the largest old one. A decrease requires the opposite strict ordering. Table~\ref{t25} distinguishes these results from cases that depend on which equilibrium is selected.

\begin{table}[!htbp]
\small\caption{Summer construction under differentiated versus ordinary service}\label{t25}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}\toprule
Access and policy & Increase & Equal & Decrease & Ambiguous\\\midrule
Independent access &10&467&0&3\\
A has first refusal &10&470&0&0\\
B has first refusal &10&455&15&0\\
B first, costless trade &10&467&3&0\\
Only A available &0&480&0&0\\
Only B available &25&455&0&0\\
\bottomrule
\end{tabular*}}
\note{Each row compares the same 480 designs with twenty premium summers. Equal means every equilibrium pair gives zero change. The last column includes cases where the result depends on the equilibrium selected.}
\end{table}

Allowing costless trade removes all 15 losses under nontransferable first refusal and creates three losses in other designs. The ten gains survive. Under independent access no decrease is forced across all equilibria. In three cases the selection matters, and a comparison of different equilibria can show a loss. None of these counts estimates the prevalence of a delivery constraint.

The effect is sensitive even within the example. At a 9.45\% discount rate B needs at least eight premium summers to take the nontransferable slot. Holding the \$430 starting value fixed, the reversal survives a reduction in the northward transfer limit from 1,900 to 1,600~MW and disappears at 2,200~MW. Records of equipment commitments and secondhand sales \citem{12} make a competing use plausible. They do not establish that two projects had claims on the same equipment at the same time. The priority rule is a hypothesis about access to equipment, separate from the MISO interconnection queue.

\section{Who can pay for the change?}
\label{sec:pay}
The campus pays \$24.954 million annually for its own capacity under differentiation. That figure leaves out the effect on other buyers. In Table~\ref{t26}, we subtract the site's purchases, fixed plans and self-scheduled resources from northern obligations and price the remaining quantity by season. We assume that both offsets fully hedge the corresponding purchases in each season. Under these assumptions the other buyers' account increases from \$447.147 million to \$467.968 million. If the developers' advantages are intrinsic cost reductions, the difference of \$20.821 million is the increase relative to either reference.

Suppose instead that existing buyers finance the developers' advantages in full. Under ordinary service they pay A an additional $500\times\$35{,}000=\$17.5$ million per year. Under differentiation they pay B $100\times\$31{,}000=\$3.1$ million. Switching projects saves \$14.4 million in support. After this saving, protection against the pricing change requires \$6.421 million a year. Protection against the entire cost increase relative to no campus requires \$23.921 million.

These are different promises to existing customers. Including its own purchases, the campus would have to cover \$31.375 million a year for the first promise or \$48.875 million for the second. Both figures are conditional on the modeled account. A full retail comparison would also include avoidable network investment, other service costs and contractual adjustments [\rkey{13}, \rkey{14}, \rkey{15}]. Whether the campus would voluntarily pay either amount is a separate question.

Hedging can change which protection requires a surcharge. Suppose buyers also hedge half of each season's residual volume, measured without the campus. The hedge offsets \$19.026 million of the annual increase in the other buyers' account. Against ordinary service these buyers now save \$12.605 million, so the minimum surcharge falls to zero. Against no campus they still need \$4.895 million. The underlying investments are identical in both calculations.

\subsection{A participation condition for a voluntary tariff}
Consider a specified service plan and one billing period. After deducting the sponsor's capacity bill for this plan before the surcharge, let $C\ge0$ be the supplier receipts still required. Let $K\ge0$ be the maximum payment permitted from existing customers. The sponsor pays a surcharge $t$ to stay with the plan. If it takes an available alternative $i$, it incurs an additional private cost $w_i$ relative to that same bill and remains liable for a fraction $r_i\in[0,1]$ of the surcharge. The cost difference may be negative. Comparisons include the cost of meeting the site's service requirement under each alternative.

\pro{Theorem 1 (minimum charge for cost recovery)}Suppose payments must be nonnegative and must exactly cover the required receipts without an outside subsidy. The sponsor may stay when indifferent. A feasible surcharge exists if and only if
\begin{equation}\label{eq:floor}
  (1-r_i)f\le w_i\quad\text{for every available alternative }i,
  \qquad f=\max(0,C-K).
\end{equation}

\textit{Proof.} The residual payment by existing buyers is $C-t$. The restriction $0\le C-t\le K$ and the sponsor's nonnegative charge imply $f\le t\le C$. Staying is optimal if $t\le w_i+r_i t$ for every $i$. Since each $1-r_i$ is nonnegative, lowering any feasible charge to $f$ preserves every one of those inequalities. Conversely, if \eqref{eq:floor} holds, charge $f$ to the sponsor and $C-f$ to the other buyers. This allocation meets all the stated conditions. \hfill$\square$

For the buyer-financed example in Table~\ref{t26}, all quantities in the funding test can be expressed in millions of dollars per year. After the site pays for its own capacity, $C=467.968+3.100=471.068$. With ordinary service as the reference, $K=447.147+17.500=464.647$. Using absence as the reference lowers $K$ to 447.147. The two floors follow directly from \eqref{eq:floor}. The public record does not identify the campus's outside costs, so it cannot establish that the campus would pay either charge.

A sponsor who can decline the agreement and still receive identical service at no additional cost has an alternative with $w_i=r_i=0$. No positive voluntary surcharge passes that test. Earlier energization, different backup rights or an enforceable minimum payment could change the comparison. The useful disagreement is then over what the sponsor can actually do, what the supplier must receive or how much existing customers may be charged. The proof gives a different role to each of those inputs.

A tariff can fail even if some allocation of costs works in every state. Suppose two customers must cover \$10. In one state their maximum acceptable payments are \$8 and \$2, and in another the amounts reverse. If bills can adjust, the pair can cover \$10 in both states. If bills are fixed in advance, neither can promise more than \$2, so the most the pair can guarantee is \$4. Appendix~\ref{app:choices} establishes the general result and shows how a joint withdrawal option can invalidate it.

\subsection{What the utility records identify}
We reconstructed eight seasonal net positions for Duke Energy Indiana from its cleared resource charts \citem{16}. Table~\ref{t27} reports both readings of the disputed winter position. Subtracting owned generation, signed transfers, exclusions, contracts and demand response from the final planning obligation reproduces each chart's net transaction within 1~MW. Comparing an obligation with gross offers instead can even reverse the sign. In spring 2025/26, 6,011.9~MW offered against a 5,771.4~MW obligation suggests 240.5~MW to spare \citem{17}. The cleared chart shows a 238~MW purchase.

\begin{table}[!htbp]
\small\caption{Duke Energy Indiana net purchases and gross auction expense}\label{t27}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}\toprule
Planning year & Summer & Fall & Winter & Spring & \$m/year\\\midrule
2025/26&133&310&205&238&12.882\\
2026/27, chart&170&385&$-191$&565&7.602\\
2026/27, caption&170&385&191&565&8.838\\\bottomrule
\end{tabular*}
\note{Net purchases in MW, valued at published Zone 6 clearing prices with equal prices for associated resource positions. Annual amounts omit bilateral costs, other rights, adjustments and retail reconciliation.}
\end{table}

In winter 2026/27 the chart shows a sale of 191~MW while the caption describes a purchase of 191~MW. The other bars imply a sale of 192~MW, favoring the chart. We retain both readings because the difference changes the annual estimate by \$1.237 million. Even with the sign resolved, estimating the retail effect would require the bilateral contracts, resource-specific adjustments and reconciliation entries. Appendix~\ref{app:bills} shows how the resulting uncertainty can change a buyer's estimated gain into a loss.

The customer's own alternatives present the same measurement problem. In one calculation under DTE Electric's standby provisions \citem{18}, a 400~MW outage lasting an hour on one qualifying day incurs \$684,000 in unscheduled standby demand charges. Two half-hour outages on separate qualifying days require the same 400~MWh and incur \$1.368 million. A model using only energy purchases would assign the two alternatives the same cost. Failure timing therefore enters the participation test as well as the physical reliability analysis.

\section{Reliability when the customer brings its own power}
\label{sec:risk}
A customer can respond to the proposed charge by building onsite generation, arranging a bilateral purchase or limiting its right to draw from the grid. We use \emph{bring your own power} (BYOP) for these private supply arrangements. Their effect depends both on what the facility contributes in a difficult hour and on which public resource would have been available otherwise.

The distinction appears in the historical records. Between the summers of 2025 and 2026, MISO reported an increase of 1,595.7~MW in confirmed behind-the-meter installations. Over the same period, accredited capacity in that category fell by 8.6~MW and commitments fell by 9.9 zonal resource credits [\rkey{8}, \rkey{9}]. Commitments rose in each of the other three seasons. These aggregates cover many kinds of customers. Identifying the cause would require tracking the same facilities through installation, accreditation, commitments and performance.

\subsection{What a private project displaces}
Suppose $A$ MW would be purchased for the public system if adequate equipment were available. Let $B$ MW be the total that can be delivered in time and $d\in[0,B]$ the portion reserved first by a private project. Write $[x]_+=\max(x,0)$. The reduction in public purchases is
\begin{equation}\label{eq:displace}
 \min(A,B)-\min(A,B-d)=[d-(B-A)_+]_+ .
\end{equation}
If there is slack, the first units of private demand use that slack. Each additional unit then displaces one public MW. A reduction $R\ge0$ in the customer's credited obligation fully covers this loss if and only if $d\le (B-A)_++R$. This accounting result assumes a divisible common input. Section~\ref{sec:entry} instead considered an indivisible opportunity to build one of two projects.

In the illustrative service menu in Appendix~\ref{app:choices}, a sponsor receives a quote for 53.5485~MW of new public procurement. At that fee it chooses 500~MW of onsite generation with full grid backup. If both projects draw on a 525~MW supply pool, only 25~MW remain for the public project. If the private project obtains equipment independently, all 53.5485~MW remain available. The sponsor makes the same choice in both cases. Its decision by itself reveals little about the lost public supply.

\subsection{Frequency, severity and outage timing}
To examine the physical consequences, we construct a separate summer model that matches the seasonal shortage frequency, hours and energy reported in MISO's adequacy study \citem{19}. When outages are more likely during existing deficits, a grid-backed 500~MW onsite generator can replace 482.85~MW of firm public capacity before the modeled frequency of shortage days exceeds that of grid-only service. If the criterion is expected unserved energy, the corresponding threshold is only 451.74~MW. A generator that operates during many near misses can prevent shortages on those days while failing during a few deeper deficits.

We use 465~MW of displacement to test the interval between the two thresholds. This is a stress test, distinct from the 400~MW construction difference in Section~\ref{sec:entry}. In the model, expected shortage days fall from 0.082051 to 0.081835 per summer while expected unserved energy rises from 1,105.961 to 1,109.313~MWh. The disagreement survives all 48 specifications in that family. In a different test using the available raw hourly demand reports and a 10\% conditional outage rate, just one of 22 comparisons shows both fewer shortage hours and greater energy loss. The latter test measures hours instead of days and uses a different distribution of deficits. Neither count gives a probability for an operating site.

The strongest check on this interpretation comes from periods when the system operator reported what actually happened. Of 3,672 hours from June through October 2026, 3,646 have sufficient data to compute the committed economic maximum plus scheduled net imports less load at the hourly peak \citem{20}. Four balances are negative. Three occur on September 2 or 17, dates on which MISO reported serving load reliably \citem{21}. Emergency capability and the ability to move power across constraints are missing from the simple balance. Its negative part would misclassify those observations as unserved load.

We therefore use the balance only as an indicator of stress. We also reconstruct two sequences at five-minute resolution from reported emergency events, placing a one-hour onsite outage first during the disruption and then later that evening. Table~\ref{t32} illustrates why the time of failure can reverse the comparison.

\begin{table}[!htbp]
\small\caption{Effect of outage timing on the stress measure relative to grid service}\label{t32}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}\toprule
Date & Starting margin & Outage during shock & Outage at 22:00\\\midrule
September 2 &4,500 MW&$+175.21$ MWh&$-11.67$ MWh\\
September 17 &7,000 MW&$+238.13$ MWh&$-14.58$ MWh\\\bottomrule
\end{tabular*}
\note{The starting margin equals the full imposed shock by design. Response reaches 1,050~MW over 30 minutes. Recovery takes 30 minutes. The coincident outages begin at 19:05 and 18:25 respectively.}
\end{table}

Of 180 simulated paths with the full reported shocks, 72 imply a service gap before adding the campus. We reject those paths as inconsistent with the reported service outcome. After removing duplicates, 84 distinct paths remain. A coincident outage makes onsite supply worse than grid service in 26, leaves the stress measure unchanged in 56 and improves it in two. In all 26 adverse cases, moving the same outage to 22:00 reverses the sign. The historical service record rules out some assumed response paths, but it cannot distinguish among the paths that survive. Appendix~\ref{app:risk} gives the construction and its limitations.

\section{Implications for a capacity auction}
\label{sec:conclusion}
The case for differentiated pricing is strongest when a supplier can document a project that would proceed only with the additional revenue and the customer can commit to paying for the service that project makes possible. The single-developer calculation in Appendix~\ref{app:investment} illustrates the investment condition. It assumes a \$38,000 annual advantage per credited MW and revalues a tenth of existing northern demand. The construction decision changes, procurement rises by 500~MW and the summer price falls by \$36.50 per MW-day. The same pricing change raises the price by \$9.80 when the plant is already committed. A second developer can overturn the investment result again. A proposal that cites the favorable case needs evidence about the decision date and the competing uses of supply.

For a regional transmission organization, the most informative comparison would start with two dated offers for the same location and delivery year, one under ordinary service and one under the proposed rule. A supplier relying on scarce equipment would identify the alternative buyer, reservation terms and earliest feasible delivery. If the supplier can meet both orders, the displacement mechanism loses force. If one project excludes the other, the operator can compare their accredited outputs under the same local limits. Where that information is confidential, the independent market monitor could test the competing accounts. Table~\ref{t33} identifies the observations that would change the interpretation of each comparison.

The settlement inquiry then has a precise purpose. For each viable project, calculate the lowest additional charge consistent with the stated protection for existing customers. Ask which alternative the campus could take at that charge and which payments would survive. A cost allocation can pass this test in aggregate while failing for a particular participant. Finally, examine the operating right being purchased. If a subscription moves an interruption from the campus to another customer, the tariff has redistributed risk even if the total shortage is unchanged.

\begin{table}[!htbp]
\small
\caption{Evidence that distinguishes competing explanations}\label{t33}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{.21\linewidth}>{\raggedright\arraybackslash}p{.35\linewidth}>{\raggedright\arraybackslash}p{.37\linewidth}@{}}
\toprule
Claim & Evidence to examine & Finding that weakens the claim\\\midrule
The rule induces entry & Dated commitments, alternative orders and investment approvals & The project had already secured financing on ordinary terms.\\[5pt]
A private order displaces supply & Equipment identifiers, reservation dates and feasible delivery points & Either the supplier could fill both orders or the alternative project could not proceed.\\[4pt]
The class can pay & Individual exit rights, standby obligations and competing offers & A member can obtain comparable service for less than its assigned share.\\[4pt]
Existing buyers are protected & Net positions, indexed hedges, adjustments and retail credits & A lower clearing price leaves a higher bill after the cost of support is allocated.\\[4pt]
Service improves & Site output, fuel availability, local constraints and interruption orders & The same shortage is reassigned to other customers or becomes more severe.\\\bottomrule
\end{tabular*}
\end{table}

These tests leave a welfare comparison open. The historical offer files reveal no private cost of delay, the public utility records leave some payments unresolved, and the event histories contain no measured outage sequence for the hypothetical campus. An administrative demand curve cannot supply those observations. The contribution of formalizing the problem is to locate the disagreement. A claim about additional capacity can fail because another plant would have used the slot, because the customer can avoid the charge, or because the promised power cannot arrive when needed. Each explanation calls for different evidence.

The order of the decisions is the practical implication. Establish who would build under ordinary terms before crediting a premium with new supply. Establish the service rights before asking what the customer will pay. If either comparison is missing, a regulator can still evaluate a proposed transfer of costs, but the case for buying additional reliability remains unproved.

\medskip
\noindent{\small\textit{Data and disclosure.} The evidence cutoff is 23 December 2026. The study extends a summer auction analysis to two planning years. Subsequent project announcements are excluded from the historical clearing inputs. The accompanying archives provide the proofs, numerical methods and sources for the data. Appendix~\ref{app:lean} identifies the 40 checked statements and the limits of their coverage. Generative AI assisted extensively with research, drafting, numerical implementation, proof development and checking. The work has received no independent operator validation or peer review.\par}
\clearpage
\pdfbookmark[0]{Technical appendices}{tech}
\noindent{\sffamily\small\bfseries\color{sea}TECHNICAL APPENDICES}\par
\vspace{5pt}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrlr@{}}
\hyperref[app:market]{A\enspace Auction reconstruction}&\pageref{app:market}&\hyperref[app:bills]{D\enspace Settlement and contracts}&\pageref{app:bills}\\
\hyperref[app:investment]{B\enspace Investment and entry}&\pageref{app:investment}&\hyperref[app:risk]{E\enspace Reliability tests}&\pageref{app:risk}\\
\hyperref[app:choices]{C\enspace Voluntary participation}&\pageref{app:choices}&\hyperref[app:lean]{F\enspace Formal proofs in Lean}&\pageref{app:lean}
\end{tabular*}\par
\vspace{5pt}{\color{linegray}\hrule}\par
\appendix
\renewcommand{\thetable}{\thesection.\arabic{table}}
\renewcommand{\thefigure}{\thesection.\arabic{figure}}
\renewcommand{\theequation}{\thesection.\arabic{equation}}
\newcommand{\appsec}[2]{\Needspace{8\baselineskip}\section{#1}\label{app:#2}\setcounter{table}{0}\setcounter{figure}{0}\setcounter{equation}{0}}
\renewcommand{\theHtable}{app.\thesection.\arabic{table}}
\renewcommand{\theHfigure}{app.\thesection.\arabic{figure}}
\renewcommand{\theHequation}{app.\thesection.\arabic{equation}}
\fontsize{10.35}{12.9}\selectfont\setlength{\parskip}{1pt plus .3pt minus .35pt}

\appsec{Auction reconstruction and validation}{market}
\subsection{Supply, demand and transfers}
The input register identifies nine auction files. Re-extraction from archived sources reproduced the seven retained auction tables byte for byte. Each masked offer row contains up to five additive segments. We aggregate positive widths by zone and price without treating a row identifier as permanent across seasons. Across 88 regional and seasonal records, fixed plans plus offers reconcile to reported capacity. We hold capacity in a Fixed Resource Adequacy Plan outside the offer stack and count self-schedules once among zero-price segments. Successive differences in published unforced capacity give demand widths. For the numerical reconstruction we use a one-to-one conversion to accredited MW.

Let $S_i$ be fixed and accepted supply in local zone $i$, $E$ aggregate external supply and $h$ its northern credit fraction. Let $D_N,D_S$ be accepted demand in North/Central and South and $T$ the northward transfer. With shortage slack $u_i\ge0$, impose
\begin{align}
 D_N&=\sum_{i=1}^{7}S_i+hE+T,\qquad
 D_S=\sum_{i=8}^{10}S_i+(1-h)E-T,\\
 -3000&\le T\le1900,\quad S_i+u_i\ge\max\{L_i,M_i-I_i\},\\
 S_i&\le X_i+\omega_i D_{r(i)} .
\end{align}
Here $L_i$ is the local clearing requirement, $M_i$ the initial planning reserve margin requirement, and $I_i,X_i$ the capacity import and export limits. The regional weight $\omega_i$ uses forecast load plus losses. We carry the earlier year's transfer limits into 2026/27 as an assumption and test alternatives \citem{22}.

Each supply segment $j$ has ask $a_j$ and award $x_j$. Demand step $m$ has value $v_m$ and award $y_m$. Both awards are bounded by the respective segment widths. For fixed demand candidates solve
\[
     \max \ \sum_m v_m y_m-\sum_j a_j x_j-\sum_i c_i u_i .
\]
The penalty $c_i$ is the annual zonal cost of new entry divided by season days. A shortage relaxes a local minimum without creating energy or capacity. The balance equations use one interface and exact regional balance. They omit forced excess disposal, detailed transmission flows and individual external resource limits.

We value each step at the ending row's price rounded to eight decimal places. For each region we compare its area schedule to its share of the system schedule. We solve both pairs of schedules, combine the higher regional quantities, choose the area curve on a tie and check the result against the alternative by interpolation at the regional price. If a selection fails we reverse it and test the remaining pairs as necessary. All 20 historical configurations passed. The row-based objective uses administrative values, so it cannot measure welfare without independent evidence of costs and preferences.

The solver uses HiGHS dual simplex through SciPy. We initially group adjacent demand steps, then expand the groups intersecting the effective marginal value, including ties. Repeating all 20 baselines at full resolution gave identical price and volume to eight decimal places. Absolute objective differences were below \$0.000002 per day. Indicative prices use the negative balance dual, local scarcity adjustments and a zonal cap. To recover ties we fix variables with nonzero reduced cost to their optimal bounds and binding priced inequalities to equality. We minimize and maximize MW on that face, checking the objective within \$0.0001 per day. For winter 2025/26 the range is 130,990.801--130,999.530~MW. We recover bounds on an entrant's award separately.

\subsection{Historical errors and the external supply allocation}
The public inputs lack individual external-resource allocation factors \citem{22}. We estimate $h$ from the preceding year's same season as northern final requirement less northern internal commitments and net imports, divided by external commitments. Summer gives $h=0.794633$. This uses earlier outcomes and excludes the scored year's prices, transfers and awards from the fit. We chose the specification during exploration. Only one subsequent year is available.

\begin{table}[!htbp]
\small\caption{2026/27 reconstruction using the prior seasonal allocation}\label{t2}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}\toprule
Season&System MW&Error MW&North&South$^*$&Zone 9&Price MAE\\\midrule
Summer&142,374.300&0.000&424.70&382.00&412.10&0.70\\
Fall&133,628.756&$-0.044$&33.92&33.92&33.92&0.00\\
Winter&131,982.479&$+0.179$&35.97&35.97&35.97&0.00\\
Spring&135,267.086&$-0.014$&7.61&7.61&7.61&0.00\\\bottomrule
\end{tabular*}}
\note{Errors are model minus corrected presentation \citem{8}. Prices and mean absolute errors (MAE) are dollars per MW-day. North represents Zones 1--7. $^*$South here covers Zones 8 and 10. The winter workbook reports 131,982.5~MW and the slide 131,982.3~MW. The residual against the workbook is $-0.021$ MW.}
\end{table}

For comparison with Table~\ref{t2}, the published summer prices were \$424.30, \$384.10 and \$412.10 in the respective columns. The 40 zone-season price cells have a mean absolute error of \$0.175 and maximum error of \$2.10. Repeated regional prices make these cells dependent. Mean absolute transfer error is still 17.11~MW.

Replacing $h$ with the regional demand fraction leaves summer system MW unchanged but raises the largest price error to \$54.20. That proxy's price MAE is \$4.355 in 2026/27 and \$9.660 in 2025/26. Conditioning on the current allocation recovers all 2026/27 prices at reported precision. That last comparison uses the outcome and serves only as a reconciliation.

The prior-input reconstruction improves system volume and transfer errors relative to repeating last year. It performs worse on price. In summer the northern Zone 1 price reaches \$946.60 against \$424.30 published. Combining prior supply and current local inputs introduces 691.3~MW of modeled local shortage. That hybrid exposes an incompatibility between vintages. It is no evidence of an actual supply failure.

The contrast isolates the value of knowing the combined supply inputs. With one transition between planning years, we cannot identify the influence of individual bids or estimate a distribution of future errors.

We compute three comparisons for 2027/28. The first repeats earlier outcomes. The other two use the initial demand curves \citem{23} with 2026/27 inputs and either prior or demand-share external allocation. Both model variants give a summer Zone 1 price of \$1,725.10 against \$424.30 under persistence. The gap illustrates dependence on the inherited supply assumption. The replication files give the calculation and a checksum for the twelve seasonal projections.

The four earlier implied shares also permit a sensitivity test of the award to a new 500~MW Zone 4 offer at \$430 under the premium on existing demand described below. Pooling the seasons imposes exchangeability on potentially dependent observations. The calculation below tests sensitivity to that choice.

Treat the four prior implied shares as conditionally normal with mean $m$ and variance $v$. We use $v\sim\mathrm{InvGamma}(2,b)$ and $m\mid v\sim N(m_0,v/\kappa)$. The three $(m_0,\kappa,\sqrt b)$ settings in Table~\ref{t23} order are $(.75,.25,.03)$, $(.735,4,.03)$ and $(.75,.25,.075)$. The posterior predictive Student distribution has eight degrees of freedom. Restrict it to $[0,1]$ and integrate by cell mass at 501 nodes. Each node uses both auction arms. Every selected curve passed. The code retains the 251-node comparison.

\begin{table}[!htbp]
\small\caption{External allocation and the new offer's predicted award}\label{t23}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}\toprule
Prior&Central 90\% for $h$&5th MW&Median MW&95th MW\\\midrule
Light weight&.754--.830&0&57.58&115.68\\
More weight on .735&.697--.833&0&100.39&201.32\\
Higher dispersion&.712--.872&0&57.58&179.91\\\bottomrule
\end{tabular*}}
\note{These are gross awards with the premium. Some low-share cases would clear an entrant even without the premium. Under the light prior the mean paired increase is 56.79~MW.}
\end{table}

All three intervals for $h$ contain the four later implied shares. The sample is too small to establish coverage. Under the light prior, halving the integration step changes the 95th percentile by 3.06~MW. The models do not estimate a posterior for private costs, departure fees or equipment displacement. Those would require observations of contracts and projects.

\subsection{Separating the effect of an offer from the effect of value}
In this experiment a share $s$ of each existing northern step receives a premium $\Delta$, with $s=0.10$ and $\Delta$ equal to zero or \$100 per MW-day. At zero, splitting the schedule preserved northern price and system MW in all 20 historical specifications. With a premium and existing supply, the increases in fall, winter and spring were 654.74, 139.15 and 81.18~MW respectively, compared with zero in summer. Where the shifted price would fall below the published range we use the last public quantity.

Hold constraints and incumbent bids fixed. Let $Q_{ep}$ be system procurement when an extra offer is available ($e=1$) or absent ($e=0$), and the class premium is active ($p=1$) or zero ($p=0$). The premium adds $Q_{11}-Q_{10}$ conditional on the offer. The offer adds $Q_{11}-Q_{01}$ conditional on the premium. The difference of differences
\[
 J=(Q_{11}-Q_{10})-(Q_{01}-Q_{00})
\]
measures how much the offer changes the premium's effect. Table~\ref{t4} varies the offer quantity, and Table~\ref{t5} varies its ask. These comparisons measure a procurement response to an available offer. Establishing that a pricing change caused the plant to be built requires the separate investment comparison in Appendix~\ref{app:investment}.

\begin{table}[!htbp]
\small\caption{Summer 2026 awards to a Zone 4 offer at \$430 per MW-day}\label{t4}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrr@{}}\toprule
Offer MW&Award at $\Delta=0$&Award at $\Delta=100$&Shifted northern price\\\midrule
0&0&0&435.10\\
25&0&25&432.70\\
40&0&40&431.20\\
50&0&50&430.30\\
500&0&52.4984--53.5485&430.00\\\bottomrule
\end{tabular*}}
\note{Prior-year proxy. Awards equal additions to system procurement in these rows. The final interval contains equally optimal volumes on the \$430 step. Later experiments select the upper endpoint rounded to four decimals. This choice makes no claim about the operator's tie rule.}
\end{table}

\begin{table}[!htbp]
\small\caption{Effect of changing the ask for a 500~MW Zone 4 offer, summer 2026}\label{t5}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}\toprule
&\multicolumn{2}{c}{Entrant award (MW)}&\multicolumn{2}{c}{Effect of premium}\\
Ask (\$/MW-day)&No premium&Premium&System MW&North price\\\midrule
All 45 northern prices&500.00&500.00&0.00&$+9.80$\\
410.00&155.16&265.44&110.27&0.00\\
412.10&132.91&243.01&110.10&0.00\\
430.00&0.00&53.55&53.55&$+5.30$\\
450.00&0.00&0.00&0.00&$+10.40$\\\bottomrule
\end{tabular*}
\note{Highest optimal system volume in each arm. Price changes in dollars per MW-day. Original transfer limits and lagged proxy. Differences use unrounded quantities. The \$412.10 observation is a southern price moved to Zone 4.}
\end{table}

Of 2,672 positive-quantity segments, 2,218 are northern. The northern maximum is \$352 and the Zone 4 maximum \$36.26. The maximum across all zones is \$412.10. Reusing 51 northern prices from 2025 brings the union to 83. Each clears the full block in both arms of this 2026 experiment. Existing bids give no estimate of the cost of a prospective entrant.

MISO reports a Zone 4 conduct threshold of \$36.27 [\rkey{8}, slide 31]. Under the historical manual [\rkey{11}, pp.~120--122], covered resources have a default reference level of zero. Resource classification, a specific reference request and a separate impact test matter. The \$430 example exceeds the published screen by a factor of 11.86. The screen is distinct from the seasonal bid cap. We establish neither permission for this bid nor automatic mitigation.

A separate bilateral price may exceed the screen. Hallador disclosed \$550 per MW-day on a future sale from existing Merom capacity \citem{24}. Different delivery dates, location and obligations prevent using it to calibrate this entrant.

The auction experiment crosses three external allocations, three northbound limits, two class sizes, two offer locations, three definitions of incumbent supply and six asks. These give 648 summer 2026 comparisons. Table~\ref{t6} shows five cases at the same ask. Another 102 comparisons cover other seasons, vintages or allocation treatments. Each comparison has four arms. Shared baselines and repeated outcomes make these design points dependent.

\begin{table}[!htbp]
\small\caption{Effect of the transfer limit on procurement with a \$430 offer}\label{t6}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rlrrrr@{}}\toprule
North limit&Site&$Q_{01}-Q_{00}$&$Q_{11}-Q_{10}$&$J$&Award\\\midrule
1,400&Zone 4&0.00&55.07&55.07&500.00\\
1,900&Zone 4&0.00&53.55&53.55&53.55\\
1,900&Zone 9&0.00&0.00&0.00&0.00\\
2,400&Zone 4&95.30&95.30&0.00&0.00\\
2,400&Zone 9&95.30&95.30&0.00&0.00\\\bottomrule
\end{tabular*}
\note{MW, prior-year external proxy, 10\% class, intact incumbent stack. The award column is the added offer in the premium arm.}
\end{table}

With the 1,900~MW limit, scaling the class to $500/104{,}958.3$ of existing northern demand raises the northern price to \$425.20 and produces no award to the \$430 block. This test changes the share of \emph{existing} load. In Section~\ref{sec:entry} the site is an \emph{addition} to demand.

Reduce every Zone 9 non-plan offer by 1\%, including self-scheduled supply. This removes 213.687~MW. Before entry the model has 34.887~MW of local shortage. Under the premium the Zone 4 offer wins 53.55~MW yet leaves that shortage intact. Move the same \$430 block into Zone 9 and 34.887~MW clear there with or without the premium. The shortage disappears.

Cutting only positive-price Zone 9 offers removes 22.591~MW and creates no shortage. The first experiment withdraws self-scheduled availability as well as merchant supply. A genuine loss of deliverability and a change in discretionary bids need different evidence.

\subsection{How a prior commitment changes the order}
A simpler calculation isolates the accounting choice. Let $Q=104{,}958.3$ MW be northern commitments plus net imports in the summer reconciliation. This uses the observed regional allocation. Linear interpolation of the published northern curve gives $D(430)=104{,}899.6838$ and $D(330)=105{,}985.8626$ MW [\rkey{8}, \rkey{10}]. At the shifted ask the large class requests $L=0.1D(330)=10{,}598.58626$ MW.

Suppose the sponsor receives credit for $z$ earlier MW. With $e$ MW available, the incremental order is
\begin{equation}
                   q(z)=\min\{e,\max(0,L-z)\}.
\end{equation}
For any positive target $g$, the award meets $g$ precisely when $e\ge g$ and $z\le L-g$. This holds throughout a closed interval of eligible credits if and only if it holds at its upper endpoint. If class and incumbent capacities for holding old rights are $A_c,A_o$, the possible interval is $[\max(0,Q-A_o),\,\min(Q,A_c)]$ when ordered.

\begin{table}[!htbp]
\small\caption{Full credit sensitivity for a 500~MW block}\label{t10}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrr@{}}\toprule
Credit rule&Inherited MW $z$&Purchase MW\\\midrule
No prior sponsor credit&0&500\\
Last credit supporting the full block&10,098.58626&500\\
Preserve proportional rights&10,495.83000&102.75626\\
Pool prior rights at the new price&10,548.58458&50.00168\\
Largest credit compatible with 40 MW&10,558.58626&40\\
Request already covered&10,598.58626&0\\
All rights assigned to sponsor&104,958.30000&0\\\bottomrule
\end{tabular*}}
\note{The unrestricted range allows idle credits. On the sloped segment each additional MW of prior credit reduces purchases by one MW. The extreme assignments are accounting bounds.}
\end{table}

Under the pooling rule in Table~\ref{t10}, $z=Q-0.9D(430)$. The class receives 52.75458~MW of earlier incumbent rights. Protecting their original volume excludes this transfer. The separate contract then requires 102.75626~MW to fill the same request. Protecting expenditure and protecting capacity rights impose different constraints.

The pooled result matches the upper endpoint of the outcome-conditioned step model, whose range is 48.95158--50.00168~MW. The prior-year allocation in Table~\ref{t4} leaves fewer northern MW before entry.

\appsec{Investment, competing offers and delivery dates}{investment}
\subsection{The financial threshold for one developer}
For the premium on a tenth of existing demand in Appendix~\ref{app:market}, let $R_0$ and $R_1$ be gross annual capacity receipts per accredited summer MW without and with the class premium. Let $N$ be the annual net benchmark and suppose the plant is built when the return covers $N$, including equality. If $R_1>R_0$, an annual cost advantage $u$ causes the developer to build only with the premium precisely when
\[
                         N-R_1\le u<N-R_0.
\]
The offer can be divisible even when the investment is indivisible. The annual receipts reflect whatever portion actually clears in each season.

\begin{table}[!htbp]
\small\caption{Annual capacity receipts per summer MW}\label{t7}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}\toprule
Size (MW)&Summer ask&No premium&With premium&Switch width\\\midrule
40&36.26&45,746&46,694&948\\
100&36.26&45,222&46,169&948\\
500&36.26&41,240&42,141&902\\
40&430.00&7,023&46,694&39,670\\
100&430.00&7,023&28,207&21,184\\
500&430.00&6,427&10,664&4,237\\\bottomrule
\end{tabular*}
\note{Only summer has a premium. Equal seasonal credit, zero non-summer asks, lagged allocation, highest-volume solution. Receipts and widths in dollars per MW-year. In the last row the width robust to award ties falls to \$4,154 at the selected price. High asks assume eligibility.}
\end{table}

Table~\ref{t7} shows how a high ask can widen the switching interval even as it reduces receipts without the premium. With no additional offset, none of 36 combinations of size, ask, seasonal credit and external allocation covers the benchmark. The 396 comparisons apply eleven possible offsets to each combination. They are annual screens. Lead times, revenue risk and strategic offers remain outside the model.

Figure~\ref{f2} uses 500~MW and the highest released Zone 4 offer price, \$36.26 per MW-day. The premium raises annual capacity receipts per accredited MW from \$41,239.58 to \$42,141.18. The switching interval is $[\$37{,}503.84,\$38{,}405.44)$ to the nearest cent. Set $u=\$38{,}000$ deliberately inside it. No source establishes that a developer has this offset.

\begin{figure}[!htbp]
\small\caption{Northern summer price conditional on the construction decision}\label{f2}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\small]
\node[font=\sffamily\bfseries\small] at (5.1,3.1){Original valuation};
\node[font=\sffamily\bfseries\small] at (10.65,3.1){With premium};
\node[anchor=west] at (0,2.16){Absent};
\node[anchor=west] at (0,.45){Built};
\foreach \x/\y/\lett/\amt/\clr in {5.1/2.16/A/424.70/sea,10.65/2.16/B/435.10/slate,5.1/.45/C/378.40/slate,10.65/.45/D/388.20/sea}{
\filldraw[fill=\clr!6,draw=\clr,line width=.65pt,rounded corners=2pt] (\x-1.75,\y-.54) rectangle (\x+1.75,\y+.54);
\node[text=\clr,font=\sffamily\bfseries] at (\x,\y){\$\amt};}
\draw[->,color=slate,thick] (6.93,.45)--(8.78,.45);
\draw[->,color=slate,thick] (6.93,2.16)--(8.78,2.16);
\draw[->,color=sea,very thick] (6.91,1.87)--(8.78,.71);
\end{tikzpicture}
\par
\note{Prices are dollars per MW-day. Horizontal arrows hold construction fixed. The diagonal follows the investment decision at the assumed \$38,000 annual advantage per MW.}
\end{figure}

Conditional on the plant being built, it clears 500~MW both times. The northern price rises \$9.80 per MW-day, approximately 6.16~MW shift from South to North/Central and the total volume is unchanged. When construction remains a choice, the margin moves from $-\$405.44$ to $+\$496.16$ per MW-year. The plant enters, system procurement rises 500~MW and the northern summer price falls \$36.50. Both comparisons use identical transmission limits.

\begin{table}[!htbp]
\small\caption{Investment at an annual cost advantage of \$38,000 per MW}\label{t8}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}\toprule
External allocation&Other seasons at 100\%&Other seasons at 80\%\\\midrule
Prior-year estimate&Build only with premium&Never build\\
Regional demand share&Build under either rule&Build only with premium\\\bottomrule
\end{tabular*}
\end{table}

The 80\% column in Table~\ref{t8} reduces credited MW outside summer and re-clears those seasons. A real decision needs credible forecasts of receipts. The price errors in the prior-input exercise show why a retrospective fit alone cannot supply them.

Add a separate Zone 4 block to both policy arms at the same \$36.26 summer ask and zero elsewhere. Retain full off-season credit and the lagged allocation. In a scan from zero through 75 additional MW in whole units, 53~MW leave \$8.56 of annual margin per credited MW with the premium. At 54~MW the margin is $-\$0.64$. Resolving all original demand steps at both points gives the same prices. This threshold depends on discrete price steps. At 100~MW the margin is $-\$377.84$ in Zone 4 but $+\$431.76$ if the rival instead locates in Zone 9.

\subsection{Annualization and duration of the revenue commitment}
Before settlement adjustments, one fully cleared MW at Zone 4 prices yields \$79,070.56 in 2025/26 and \$46,059.74 in 2026/27. The corresponding yearly net cost benchmarks are \$78,456.15 and \$79,645.02. The gross gap changes from a \$614.41 surplus to a \$33,585.28 shortfall.

Replacing only the 2026 summer price with \$430 gives \$39,560 for summer plus \$7,024.14 for the other seasons. Closing the annual gap requires \$789.36 per summer MW-day if the other prices stand. A flat payment over 365 days would require \$218.21. Both calculations assume an entire accredited MW sells throughout.

We also annualize investment per physical MW. Let $I$ be capital, $c$ fixed operating cost, $i$ the discount rate and $A_n=[1-(1+i)^{-n}]/i$. The calculation requires $I/A_{20}+0.015I+c$ before net energy and ancillary margins. The central illustration uses 9.45\%, 90\% accreditation and \$52,734.98 of assumed noncapacity margin per physical MW-year. The two capital costs in Table~\ref{t9} come from distinct sources [\rkey{24}, \rkey{25}, \rkey{26}].

\begin{table}[!htbp]
\small\caption{Required price per accredited MW-day}\label{t9}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrr@{}}\toprule
Capital scale&Summer replacement&Flat annual rate\\\midrule
National turbine sample, \$841/kW in 2024&\$729.16&\$203.03\\
Project scale, \$800 million for 460 MW&\$2,065.10&\$539.76\\\bottomrule
\end{tabular*}
\note{Escalate the national figure for two years and \$6.87/kW-year of fixed operating expense for three years at 2.03\%. The summer column retains published non-summer prices. The calculations describe generic plants.}
\end{table}

A contract for $z=53.5485$ MW at \$430 over $h$ summers on a project with 500 summer credits changes the break-even annual margin per physical MW by
\[
 .90(430)(92)(z/500) A_h/A_{20}.
\]
For one, five and twenty summers, the widths are \$394, \$1,658 and \$3,813. The comparison holds other-season sales fixed and assumes no summer revenue without this contract. The plant has $500/.90$ physical MW. A plant can proceed without the contract, be induced by it or remain uneconomic. Only the middle case supports an entry claim.

If a different contract requires all 500~MW or none, the administrative objective under the premium at the \$430 ask falls by \$9,264 per day for full purchase. At 100~MW it rises by just \$29. Neither calculation measures developer profits. The actual auction permits partial acceptance.

For the earlier low-ask case with a 500~MW project and no rival, the premium has an annual value of \$901.60 per credited MW. With an advantage of \$38,000 per MW-year, the remaining deficit without the premium is \$405.44. For $h$ summers of support and a twenty-year investment, the present value in dollars is approximately
\[
           500(901.60 A_h -405.44 A_{20}).
\]
Five premium summers leave a \$59,527 deficit and six give a \$202,707 surplus using unrounded margins. Even twenty premium summers fail if the separate advantage ends after year nineteen. This is different from the partial \$430 contract.

\subsection{Entry with two developers}
The campus experiment in Section~\ref{sec:entry} changes only the valuation of the additional site. Developer A offers 500 summer MW in Zone 4. Developer B offers 100 or 500 in Zone 4 or 9. We cross those choices with the prior seasonal allocation or the regional demand share and two common off-season credit ratios, 0.8 and 1. In thousands of dollars per credited MW-year the two sets of cost advantages are
\[
      u_A\in\{0,32,35,38,40\},\quad
      u_B\in\{0,30,31,35,38,40\}.
\]
The resulting $2^4(5)(6)=480$ designs include both inactive and independently viable projects. The net benchmark depends on the zone, \$79,645.02 for Zone 4 and \$75,952.28 for Zone 9.

In each of the four build configurations we add the campus award $z$ to the northern demand balance and to Zone 4 demand for export accounting. The old load weights apply to other demand only. Local requirements, generation accreditation, reserve targets and transmission limits remain fixed. We constrain $0\le z\le500$ in summer for flexible service and $z=500$ for firm service. All other seasons require 500~MW when the site is present. All profiles clear without local shortage slack. Four full-resolution summer solves check both solo projects at both bid levels.

Across the seven specifications we test absence, ordinary service, differentiated service, two fixed-quantity controls at the two values, and a premium applied to 10\% of existing northern demand with and without an additional firm site. For a project committed for twenty years, we replace ordinary annual receipts $R_i^O(m)$ by $R_i^O(m)+(R_i^D(m)-R_i^O(m))A_h/A_{20}$ when differentiation lasts $h$ summers. We hold competitors fixed in the continuation period. A profile survives under independent access if neither developer has a strictly profitable unilateral deviation. Under a single right the holder accepts a nonnegative solo margin. The trading case requires strict gains to both parties.

Across seven market specifications, three durations and 480 designs we find 9,782 games with one pure equilibrium and 298 with two. Joint entry weakly reduces each developer's margin relative to entry alone in all 10,080 games. As a further comparison, revaluing one tenth of prior northern demand with the campus quantity fixed gives 36 unambiguous increases, 441 unchanged outcomes and three ambiguous cases at full duration with independent access. In the three ambiguous comparisons for independent access in Table~\ref{t25}, the possible changes in construction are $-400$, 0 or $+400$ MW in two designs and $-400$ or 0~MW in the third. In the two symmetric cases, both developers remain possible winners under either rule. Selecting a different element of the same set cannot identify an effect of the rule.

The duration and bid checks reinforce the distinction. With one or five premium summers, nontransferable B priority leaves construction unchanged in all 480 cases. With trade, one case at each duration loses 400~MW. At B's \$38,000 advantage the transfer reversal requires ten premium summers, while \$40,000 requires just one. In the \$31,000 example with B first and a 1,900~MW transfer limit, displacement at a \$100 increase occurs at only three of ten initial values, \$412.10, \$424.30 and \$430. At \$352 and \$400 construction instead rises by 100~MW. A zero increment preserves all decisions under fixed priority.

\subsection{Evidence on project timing and competing uses}
MISO's detailed workbooks [\rkey{8}, \rkey{9}, \emph{ZRC by Type}] separate installed MW, accreditation and committed zonal resource credits (ZRCs). Between the summers in Table~\ref{t11}, reported behind-the-meter installed capacity grew by 34.5\%. The other two measures moved in the opposite direction.

\begin{table}[!htbp]
\small\caption{Summer behind-the-meter generation}\label{t11}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}\toprule
Measure&2025&2026&Change\\\midrule
Confirmed installed MW&4,630.3&6,226.0&$+1,595.7$\\
Seasonally accredited MW&4,428.8&4,420.2&$-8.6$\\
Fixed-plan ZRCs&1,284.4&1,603.7&$+319.3$\\
Cleared offer ZRCs&2,998.4&2,669.2&$-329.2$\\
Total commitments&4,282.8&4,272.9&$-9.9$\\\bottomrule
\end{tabular*}
\end{table}

Commitments rose by 276.2 credits in fall, 145.7 in winter and 106.7 in spring. The longer summer sequence is 4,129.4, 4,143.5, 4,282.8 and 4,272.9 for 2023 through 2026 [\rkey{8}, slides 27--30]. Changes in reporting, unit mix and accreditation could all explain the aggregate differences. These data do not separate data centers from other customers. A matched list of units and their eligibility histories would distinguish the explanations.

MISO's December 8 expedited review presentation \citem{27} lists 46 requests across three cycles. Of 37 with a load figure, 16 are at least 500~MW and account for 14,441 of 18,656.87 gross requested MW. All 36 with both MW and dates point past summer 2026. One has no date. The October table lists 20 under study versus 19 in the summary. We retain the row count and the discrepancy.

An approved temporary tap for 500~MW (51320) and a 1,500~MW data-center request under study (51703) support the scale of the cases. Multiple requests can describe phases of one development. None of these requests enters the historical stack as a verified operating campus.

The International Energy Agency documents orders by both utilities and data center developers \citem{28}. The project records in Table~\ref{t12} show why establishing a competing claim on a particular unit requires more detailed evidence.

\begin{table}[!htbp]
\small\caption{Project disclosures and unobserved alternatives}\label{t12}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{.19\linewidth}>{\raggedright\arraybackslash}p{.38\linewidth}>{\raggedright\arraybackslash}p{.36\linewidth}@{}}\toprule
Observation&Documented event&Unresolved comparison\\\midrule
Abbott \citem{29}&Campus cogeneration supplies about half its electricity. Purchases continue.&An operating campus illustrates coexistence, without identifying data-center behavior.\\[5pt]
River Bend \citem{29}&330~MW of utility supply and 245~MW of critical computing load are reported.&Different measures of the same project cannot be added.\\[5pt]
Richland \citem{29}&10~MW of construction service is distinguished from approved generation.&The intended operating load has no demonstrated start date in this comparison.\\[5pt]
Turtle Creek \citem{24}&An agreement to buy unused turbines precedes a 460~MW investment decision.&The seller's alternative buyer and delivery date are unknown.\\\bottomrule
\end{tabular*}}
\end{table}

The Turtle Creek disclosures identify a \$350 million equipment purchase agreement and a subsequent project scale of about \$800 million. Suppose the developer faces a decision about continuing after it has paid for the equipment. Let $V$ denote net resale value on abandonment, in millions of dollars. The relevant remaining capital plus forgone resale is $800-350+V$. Treat relocation as included in the total and retain full-project taxes and insurance.

At resale values of zero, half and all of the equipment price, the illustrative flat annual rates required under the financing assumptions in this appendix are \$278, \$409 and \$540 per MW-day. A flat \$430 contract passes the first two comparisons only. A summer-only \$430 replacement with the published other-season prices fails all three. The examples leave the developer's actual alternatives open.

A credible attribution of lost public capacity would match the equipment, reservation dates, competing bids, financing and feasible delivery location. If the equipment would have remained idle, the private order may instead add useful supply.

\appsec{Participation, contract timing and private supply}{choices}
\subsection{Physical limits and the timing of payments}
Theorem 1 applies to a given plan. We now allow the quantity to vary. Let $g>0$ be the desired addition, $A$ the maximum possible award, $B$ the available common input and $d$ the prior claims on it. Each public MW uses one unit of input. The five requirements are delivery of the target, protection of existing buyers, voluntary participation, recovery of the promised supplier receipts and the absence of an outside subsidy.

\pro{Theorem 2 (feasible capacity target)}Let $k\ge0$ be the unit price and $C(q)=K+kq$. Keep the outside menu fixed as $q$ changes. There exists a public award $q\ge g$ meeting all five objectives if and only if
\begin{equation}
 g+d\le B,\quad g\le A,\quad (1-r_i)kg\le w_i\quad\text{for all }i .
\end{equation}
\textit{Proof.} A feasible $q$ meets $q+d\le B$ and $q\le A$. Its minimum fee $kq$ is at least $kg$. Apply Theorem 1 and decrease the target to $g$. In the reverse direction choose $q=g$ and $t=kg$. \hfill$\square$

Thus failure of any condition rules out every fee and quantity in this contract family. When costs or outside options vary across plans, test each plan at its own floor. At least one plan must pass both its physical constraints and Theorem 1. The single-target shortcut requires the monotonic structure above.

Set $g=500$, $B=600$, $d=100$, $A=500$, $k=2$ and $K=100$. The sponsor's only alternative retains no fee. A gap of \$1,100 supports a \$1,000 charge and an incumbent payment of \$100. At \$999, every permissible award requires at least one dollar too much. These constructed cases refute an unconditional impossibility claim.

For a fixed set of state-specific plans, suppose a maximum $F=\max_s f_s$ is attained. A single advance fee works in every state precisely when $F\le C_s$ and $(1-r_{si})F\le w_{si}$ for all $s,i$. Reduce any common feasible fee to $F$ to prove necessity. Charging $F$ proves sufficiency. Incumbent payments may adjust by state. This is a guarantee for each realization, stronger than participation in expectation.

In two states let $K=10$ and let the sponsor have one outside option with no surviving charge. In the first state $C=15$ and $w=6$. In the second $C=18$ and $w=10$. Both states permit voluntary cost recovery. Figure~\ref{f1} shows why no single advance fee works in both.

\begin{figure}[!htbp]
\small\caption{Separate feasible fees and an empty intersection}\label{f1}
\centering
\begin{tikzpicture}[x=.91cm,y=.76cm,font=\sffamily\small]
\foreach \x in {4,...,11} {
\draw[linegray] (\x,.25)--(\x,2.85);
\node[below,slate] at (\x,.12){\x};}
\node[anchor=east,ink] at (3.6,2.25){State 1};
\node[anchor=east,ink] at (3.6,1){State 2};
\draw[sea,line width=5pt,line cap=round] (5,2.25)--(6,2.25);
\draw[ink,line width=5pt,line cap=round] (8,1)--(10,1);
\node[above,sea] at (5.5,2.43){\$5--6};
\node[above,ink] at (9,1.18){\$8--10};
\draw[<->,rust,thick] (6.08,1.67)--(7.92,1.67);
\node[rust,above] at (7,1.68){\$2 gap};
\node[slate,below] at (7.5,-.47){Advance charge (dollars per day)};
\end{tikzpicture}
\par
\end{figure}

The ordering of commitments matters. A fee indexed to verifiable conditions can restore feasibility here. A fixed fee could instead be combined with a larger incumbent cap, an enforceable surviving payment or additional insurance. Each changes a premise and creates a new incidence question.

For a fixed menu let $i(t)$ minimize $w_i+r_i t$, including the grid option $(0,1)$. If $t_1<t_2$ and $a,b$ minimize at the respective fees, adding the two optimality inequalities gives
\[
                     (r_b-r_a)(t_2-t_1)\le 0 .
\]
The chosen fraction weakly declines. The amount actually collected can rise or fall. The inequality alone gives no monotonicity in installed capacity, public displacement or reliability.

An advance surcharge models a service commitment with a specified payment on departure. If the customer can avoid signing the contract altogether, include that option with $r=0$. Omitting it can create apparent feasibility where no voluntary contract is available.

\subsection{Fixed and adjustable member bills}
Spreading a charge reduces one sponsor's exposure. It also creates a participation test for every other member. Let $j$ index a finite class and $s$ a possible state. Conditional on delivering the same plan, suppose member $j$ accepts exactly the fees in $[0,b_{sj}]$. The ceiling follows from the individual test when a finite bound is attained. Allow different members to face their worst alternatives in different states.

\pro{Theorem 3 (fixed class bills)}Let $C_s$ be required receipts net of earlier bills and $K_s\ge0$ the permitted incumbent contribution. Define
\[
 F^*=\max_s\max(0,C_s-K_s),\qquad b_j^*=\min_s b_{sj}.
\]
Assume a nonempty state set, attained extrema, nonnegative ceilings, independently available payments within each interval and no joint departures. One vector of nonnegative member bills works in every state if and only if
\[
 \boxed{\quad F^*\le C_s\quad\text{for every }s,\qquad F^*\le\sum_j b_j^* .\quad}
\]

\textit{Proof.} A fixed total must meet the largest floor and cannot exceed any state's receipts. Each member must pay at most its own smallest ceiling. Conversely, collect $F^*$ by assigning each member the lesser of its ceiling $b_j^*$ and the amount still required. The sum condition exhausts the requirement. Each bill is admissible in every state. The residual $C_s-F^*$ lies in $[0,K_s]$. \hfill$\square$

\begin{table}[!htbp]
\small\caption{Maximum payment by commitment date (dollars)}\label{t1}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}\toprule
Available information&Member 1 cap&Member 2 cap&Collectible total\\\midrule
State A known&8&2&10\\
State B known&2&8&10\\
Bills locked before A or B&2&2&4\\\bottomrule
\end{tabular*}
\end{table}

Table~\ref{t1} uses the two customers from Section~\ref{sec:pay} and a funding requirement of ten dollars. For a fixed split with shares $\alpha_j$, the minimum feasible total must also pass $\alpha_j F^*\le b_j^*$ for every member. Equal shares fail even in state A alone. If members may leave jointly, individual caps of six each permit a total of ten but an additional joint bound of nine defeats it. A tariff must identify both the timing of the commitment and who can opt out together.

The argument assumes that the available alternatives and their costs have been established. It does not induce truthful revelation of private costs. The distinction matters when a trade depends on information held by both parties \citem{30}.

\subsection{A sponsor choosing among eight service arrangements}
A 500~MW campus must choose one of eight service arrangements before projects claim scarce inputs. Write $p_0=\$424.30$ per MW-day for the measured summer northern price. The benchmark campus bill is $500p_0$. Option $i$ has a daily private cost $m_i$ net of energy savings, reduces billed obligations by $R_i$ MW and retains $r_i$ of the quoted fee $t$. The customer's problem is
\begin{equation}
 \min_{i:\ d_i\le B}\ \{500p_0+w_i+r_i t\},\qquad w_i=m_i-p_0R_i.
\end{equation}
An onsite unit with full grid backup receives zero billing relief. A credible limit on imports can earn relief. A private project may need equipment that the public project would otherwise use. The private draw is $d_i=\phi y_i$ for a project of size $y_i$, except for independent sourcing from another pipeline. Ties follow table order.

\begin{table}[!htbp]
\small\caption{A hypothetical daily menu at a \$23,025.86 fee}\label{t13}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}\toprule
Arrangement&$d_i$ MW&$R_i$ MW&$w_i$ (\$)&$r_i$&$w_i+r_it$ (\$)\\\midrule
Grid only&0&0&0&1.000&23,026\\
250~MW onsite&250&0&7,750&0.550&20,414\\
500~MW onsite&500&0&17,500&0.100&19,803\\
Limited backup&500&200&22,640&0.050&23,791\\
Flexible service&0&200&15,515&0.550&28,179\\
Islanded campus&500&500&35,350&0&35,350\\
Bilateral contract&500&400&49,280&0.100&51,583\\
Independent supply&0&400&47,030&0.325&54,513\\\bottomrule
\end{tabular*}}
\note{All entries except the price anchor are illustrative. Costs include assumed firming, interruption and operating trade-offs. Table~\ref{tcost} gives the underlying formulas. The auction data contain no private cost estimates.}
\end{table}

The smaller onsite project sets the fee ceiling at $\$7{,}750/0.45=\$17{,}222.22$ per day. At \$430 per MW-day the largest compatible purchase is $15{,}500/387=40.05168$ MW. The larger onsite project becomes cheaper than the smaller one above \$21,666.67. A single comparison with 500~MW of onsite capacity would overstate the first threshold.

Let $A$ denote potential public procurement, $B$ the shared deliverable supply and $d_i$ the portion reserved privately. Assume private contracts have priority. Public purchases are $q_i=\min(A,[B-d_i]_+)$, with $q_0=\min(A,B)$ before any draw. The sponsor receives a quote $t=kq_0$ before it chooses. If it changes service, the reduced project is purchased under a backstop obligation. The specified fraction of the original quote remains payable.

Equation~\eqref{eq:displace} gives the reduction in public purchases. The shared supply in Figure~\ref{f3} can support the full private project on its own. Whether it can support both projects depends on the target. Irrevocable public reservations would give the public project priority and could remove the private option from the customer's menu.

\begin{figure}[!htbp]
\small\caption{Service choice and public capacity displaced under the illustrative menu}\label{f3}
\centering
\begin{tikzpicture}[x=.125cm,y=.032cm,font=\sffamily\footnotesize]
\fill[sea!14] (0,0) rectangle (40.05168,100);
\fill[ink!12] (40.05168,0) rectangle (50.3876,100);
\fill[sea!34] (50.3876,0) rectangle (80,100);
\fill[rust!24] (50.3876,0)--(50.3876,50.3876)--(80,80)--(80,0)--cycle;
\draw[ink] (0,0) rectangle (80,100);
\draw[slate,densely dashed] (40.05168,0)--(40.05168,100) (50.3876,0)--(50.3876,100);
\draw[rust,thick] (50.3876,50.3876)--(80,80);
\foreach \u in {0,20,40,60,80} {\draw (\u,0)--(\u,-2) node[below]{\u};}
\foreach \u/\v in {0/500,25/525,50/550,75/575,100/600} {\draw (0,\u)--(-.65,\u) node[left]{\v};}
\node[rotate=90,ink] at (-10,50){Shared supply $B$ (MW)};
\node[ink] at (40,-24){Quoted public target $q_0$ (MW at \$430)};
\node[sea,font=\sffamily\small\bfseries] at (20,53){Grid service};
\node[ink,rotate=90] at (45.1,50){250~MW onsite};
\node[ink] at (65,88){500~MW onsite};
\node[rust,align=center] at (67,38){Public MW\\displaced};
\fill[ink] (53.5485,25) circle (2.2pt);
\draw[ink] (53.5485,25)--(57,13) node[right]{Linked case};
\end{tikzpicture}
\par
\note{Full overlap $\phi=1$, $500\le B\le600$. Above the diagonal the full onsite project fits alongside the target. Below it, each lost unit of slack displaces a public MW. The shaded regimes are exact within the plotted range, with grid and then the smaller project preferred at a tie.}
\end{figure}

Take the upper endpoint of Table~\ref{t4}, $q_0=53.5485$ MW. A separate agreement pays the new block at $k=\$430$ while keeping earlier supplier receipts fixed. One sponsor underwrites the entire class increment, a deliberately concentrated exposure. The operator quotes \$23,025.86 per day. The assumed shared pipeline is 525~MW. At the quoted fee, Table~\ref{t13} selects full onsite supply. Only 25~MW of the shared input remain. That offer clears in the constrained model at an indicative northern price of \$432.70. The separate agreement still pays \$430.

With earlier receipts fixed, the change in incumbent payments relative to their original bill is
\begin{equation}
                  \Delta I_i=kq_i+p_0R_i-r_i t .
\end{equation}
The second term replaces base charges no longer collected. Negative amounts are refunds, assuming sufficient incumbent payments. The account balances after switching, although incumbent protection may fail. Private project costs stay with the sponsor.

\begin{table}[!htbp]
\small\caption{Public purchases and payments after the sponsor chooses service}\label{t14}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrlrr@{}}\toprule
Case&Quote MW&$B$&Choice&Public MW&$\Delta I$ (\$/day)\\\midrule
Lower tied award&52.4984&525&Full onsite&25.0000&8,493\\
Upper tied award&53.5485&525&Full onsite&25.0000&8,447\\
Limit the offer&40.0000&525&Grid&40.0000&0\\
Retain 40\%$^*$&53.5485&525&Grid&53.5485&0\\
No input overlap&53.5485&525&Full onsite&53.5485&20,723\\
Smaller pipeline&53.5485&490&Half onsite&53.5485&10,362\\\bottomrule
\end{tabular*}}
\note{$^*$The full-backup retention parameter rises from 0.10 to 0.40. The exact threshold is 0.326844 to six decimals. No estimate of the lawful or commercially attainable rate is implied.}
\end{table}

In the upper tied case in Table~\ref{t14}, only \$2,302.59 of the quoted fee survives. If the retained fraction instead applies to actual deliveries, the full onsite project still wins, but the sponsor pays \$1,075. Incumbent exposure increases to \$9,675 per day. A claim that all customers are protected would fail under either rule.

The single-sponsor calculation assigns the entire class increment to one 500~MW site. Proportional allocation would assign it $500/10{,}495.83$ of the payment, or \$1,096.90 per day. It would stay on grid service. The remaining members would still have to accept \$21,928.95 a day between them. Their willingness to pay is unobserved.

A 40~MW offer under the separate contract costs \$17,200 daily. That leaves just \$22.22 below the participation ceiling. If the entrant instead earns the clearing price of \$431.20, the payment becomes \$17,248 and the test fails before any legacy repricing. At that price an uplift of \$6.50 over the modeled \$424.70 baseline on just 3.42 prior MW would also exhaust the separate contract's margin.

To illustrate the other extreme, reprice every modeled northern baseline MW at \$430 instead of \$424.70. For 104,954.753~MW this adds \$556,260 per day before the new award. The entire increment is then \$579,286. This calculation deliberately exposes even hedged or fixed supply. A settlement study would require the eligible quantities and contract offsets. The extra receipts are transfers, not a measure of production cost.

An incumbent 100~MW unit stays available in a one-period comparison if its payment covers an assumed \$428 per MW-day avoidable cost. Repricing saves that tranche where the frozen payment would lose it. The comparison holds prices fixed and does not feed retirement back into dispatch. It illustrates a potential cost of suppressing all incumbent repricing. The replication spans eight cost thresholds.

The alternatives matter as well. At the linked fee, a bilateral supplier must quote less than \$374.44 per MW-day to beat the onsite project. An independent supplier must quote less than \$364.08. Reducing either assumed quote by 20\% makes it win. Both receive 400~MW of obligation relief, yet only the independent option preserves the entire public award. Observing a private contract alone cannot identify lost public supply.

\subsection{Sensitivity to private costs and equipment availability}
Let $c$ be net daily cost per MW of full onsite supply, $\alpha$ the fraction qualifying for billing relief, $\beta$ the retained backup fraction for the limited arrangement and $\rho$ the retained surcharge fraction for full onsite service. Set $c=35$, $\alpha=.8$, $\beta=.5$, $\rho=.1$ and $\phi=1$ in Table~\ref{t13}. All amounts in the $m_i$ column are dollars per day.

\begin{table}[!htbp]\small
\caption{Daily private costs and surviving obligations by service choice}\label{tcost}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrr@{}}\toprule
Service&Private cost $m_i$&Relief $R_i$&Rate $r_i$\\\midrule
Grid&0&0&1\\
Half onsite&$250(31/35)c$&0&$(1+\rho)/2$\\
Full onsite&$500c$&0&$\rho$\\
Limited&$500[c+360(1-\beta)]$&$500\alpha(1-\beta)$&$\rho\beta$\\
Flexible&$250(384+c/2)$&$250\alpha$&$(1+\rho)/2$\\
Island&$500(460+c)$&500&0\\
Bilateral&$500(403+c)$&$500\alpha$&$\rho$\\
Independent&$500(416+c/2)$&$500\alpha$&$.25+.75\rho$\\\bottomrule
\end{tabular*}}
\note{Half onsite claims $250\phi$ MW. Full, limited, island and bilateral claim $500\phi$ MW. Remaining services consume none of this particular common input. Independent supply still incurs its own cost.}
\end{table}

To cover a wide parameter range without fitting an artificial supply curve, we use the interpolated northern demand screen. At ask $k$, shifted share $s$, premium $\Delta$ and eligible volume $e$ set
\begin{equation}
 A=\min\{e,[(1-s)D(k)+sD(k-\Delta)-Q]_+\}.
\end{equation}
Here $Q$ is the earlier northern commitment and $D$ is the interpolated northern quantity curve from Appendix~\ref{app:market}. Earlier MW have priority, even where a cheap entrant could displace them in the full auction. This calculation isolates the contract mechanism and omits the other zones.

Independent uniform inputs span $s\in[0,.5]$, $k\in[300,800]$, $\Delta\in[0,300]$, $e\in[0,10000]$, $B\in[0,1000]$, $c\in[0,140]$ and $[0,1]$ for each of $\phi,\alpha,\beta,\rho$. The near design changes $k$ to $[424.4,474.4]$, $e$ to $[0,500]$, $B$ to $[500,600]$ and $c$ to $[0,70]$. Below the last listed price the screen holds the last quantity. The prior credit interval follows from the order rule in Appendix~\ref{app:market}.

For each of eight scrambles with seeds 17341--17348, form matrices $X,Y$ from 20 Sobol coordinates. Replace column $j$ of $X$ with its counterpart in $Y$ to obtain $H_j$. Estimate total effects by the mean squared difference of outcomes on $X,H_j$ divided by twice the pooled variance. The first-order index is one minus the corresponding ratio for $Y,H_j$. We retain finite-sample noise. Increasing rows per matrix from 2,048 to 8,192 changes the wide loss share from 4.022\% to 3.883\%.

\begin{table}[!htbp]
\small\caption{Outcomes as shares of the designed parameter ranges (percent)}\label{t21}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrr@{}}\toprule
Outcome&Wide design&Near the summer price\\\midrule
Positive target before premium&24.878&0.000\\
Positive target with premium&32.784&57.899\\
Larger target than zero-premium control&16.888&57.899\\
More public MW than control after response&13.801&57.899\\
Fewer public MW than control after response&0.160&0.000\\
Lost public MW exceed obligation relief&3.883&2.151\\
Higher incumbent payment versus original bill&25.282&48.647\\
Positive purchase with sponsor staying&7.538&11.802\\\bottomrule
\end{tabular*}}
\note{Eight independent scrambled Sobol designs per domain. Each uses two 8,192-row base matrices. The base, hybrid and zero-premium calculations total 1,835,008 evaluations. Shares describe uniform design volume. They do not estimate customer behavior frequencies.}
\end{table}

In the wide design in Table~\ref{t21}, 3.883\% of cases end below the quoted physical target after allowing for obligation relief. Only 0.160\% deliver fewer public MW than the matched zero-premium policy. A missed target can still improve on the earlier auction. The corresponding numerical standard errors across scrambles are 0.034 and 0.012 percentage points.

Conditional on a positive target and grid preference at zero fee, the quoted charge induces a switch in 76.30\% of wide cases and 78.29\% of near cases. These high shares reflect the concentrated financing assumption. Independent supply never wins in the near design, which constrains relative costs mechanically.

\begin{table}[!htbp]
\small\caption{Largest total effects in the sensitivity analysis}\label{t22}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrr@{}}\toprule
Outcome&Domain&Leading input&Second input\\\midrule
Fee induces a switch&Wide&Ask .893&Pipeline .226\\
&Near&Premium .505&Share .485\\
Public MW&Wide&Ask .866&Pipeline .366\\
&Near&Premium .470&Share .452\\
Lost MW exceed relief&Wide&Ask .745&Pipeline .628\\
&Near&Retention .835&Overlap .605\\
Incumbent bill change&Wide&Ask .836&Pipeline .358\\
&Near&Premium .484&Share .464\\\bottomrule
\end{tabular*}}
\note{Total effects include interactions and can sum above one. For loss exceeding relief in the near design, the first-order effects of retention and overlap are only .089 and .039. The interaction structure makes a one-variable stress test incomplete.}
\end{table}

Table~\ref{t22} compares the leading sources of variation across the two domains. In the wider range the ask dominates the decision to switch. Near the summer price, the premium and class share explain more of the variation. Whether losses of public supply exceed billing relief depends on the interaction between retained payments and equipment overlap. The private contract and supplier's reservation terms would help resolve these uncertainties together.

\appsec{Settlement exposure and service terms}{bills}
\subsection{A lower clearing price and a higher buyer payment}
Let $x$ denote existing northern MW financially exposed to a change in price. In the single-developer example in Appendix~\ref{app:investment}, induced entry reduces price by \$36.50 but pays the entrant \$388.20 on 500~MW. If buyers also fund fraction $\gamma$ of the \$19 million annual offset through summer bills, their illustrative daily change is
\[
 \Delta B=194{,}100-36.50x+\gamma\,19{,}000{,}000/92.
\]
The first term pays for the new award. The second reprices prior exposed positions. The last is zero for an independent cost advantage. If a separate party pays, its cost remains outside this account.

\begin{table}[!htbp]
\small\caption{Allocation of annual support through summer bills}\label{t16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrr@{}}\toprule
Summer buyers' share&Break-even $x$ (MW)&Change at 10,223.85~MW\\\midrule
None&5,317.81&$-\$179,071$/day\\
Half&8,146.87&$-\$75,810$/day\\
All&10,975.94&$+\$27,451$/day\\\bottomrule
\end{tabular*}
\note{Constant exposed volume in both states, one summer only. The exercise excludes retail true-ups and the other three seasons. It measures transfers under a proposed accounting rule.}
\end{table}

Published summer northern requirements total 104,958.3~MW. Deduct 16,188.4 in fixed plans and 78,542.5 self-scheduled to obtain 10,227.4~MW \citem{8}. Substituting the modeled initial volume of 104,954.753 gives 10,223.853. Treating both categories as exact financial offsets is a deliberate assumption. Transactions of 6,173.7 Zone 4 credits, against 4,547.6 the preceding summer [\rkey{8}, \rkey{9}], reveal gross activity without identifying the net financial position.

In Table~\ref{t16}, allocating the full \$19 million to summer increases buyer cost by \$2.526 million. Over all four seasons, retaining all earlier purchases and adding the gross entrant award raises costs by \$1.655 million. Counting the net change in regional purchases instead gives \$18.457 million of added quantities, \$38.416 million in repricing savings and \$19 million in support. The resulting saving is \$958,522.

The net changes in northern MW are 500, 162.57, 36.91 and 67.58. Another 2.4951\% hedge on the residual exposure offsets the saving. At 3\% the annual result is a \$193,944 increase. Both ledgers assume fixed plans and self-scheduled resources fully offset the corresponding obligations. The figures depend on the treatment of existing obligations.

Return to the \$430 case. Repricing at \$5.30 above baseline costs \$54,186 per day at the smaller exposure, versus \$556,260 on the entire volume. When both full-backup options retain the entire fee, the sponsor ceiling rises to \$23,831.58, or 55.42~MW. That covers the new award by only \$805.72 daily. More than 98.51\% of even the smaller exposure must be hedged for that sponsor alone to absorb the repricing and protect all earlier buyers.

For two sponsors, let the \$23,831.58 ceiling and a \$10,000 refusal limit swap places across two states. Either state funds \$23,025.86 with adjustable shares. Fixed individual bills can collect only \$20,000 by Theorem 3. These ceilings illustrate the effect of timing.

A settlement study would need matched obligations, owned generation, bilateral rights, hedge settlement indices and retail pass-through by customer. These scenarios cannot recover a bill from the auction price alone.

\subsection{Reconciliation against disclosed positions}
One MW sold at the published Zone 4 prices for all of 2025/26 has a gross surplus of \$614.41 against the benchmark. MISO separately estimated northern settlement adjustments of $-207.40$, $-26.80$, $-7.00$ and $-14.70$ dollars per MW-day \citem{31}. Weighting by 92, 91, 90 and 92 days gives $-\$23,502$ for a constant net seller of one MW. Before any offer-cost protection the illustrative margin becomes $-\$22,887.59$. The published auction prices are unchanged.

Applied to Duke's 2025/26 purchases, the same rates yield a \$3.745 million direct credit. The commission order describes about \$4.77 million to native customers subject to reconciliation \citem{17}. The \$1.025 million gap involves different accounting boundaries. It remains unresolved.

An obligation-weighted share of estimated make-whole charges adds \$176,567 in cost. Testing the stated zonal delivery adjustments once per season or once per day yields credits of \$3.584 million or \$5.049 million after that charge. Neither convention is established by the target total. The missing entries include actual resource-level make-wholes, allocation factors and the settlement ledger. A true-up cannot be identified by selecting the calculation closest to a published estimate.

First apply the earlier \$38,000 construction example to the 2026/27 portfolio. The four seasonal price changes are $-36.50$, $-3.94$, $-2.03$ and $-0.61$ dollars per MW-day. Holding signed MW fixed saves \$705,710 on the chart reading or \$775,501 on the caption reading before allocating any new purchases or support.

The regional increase in quantity payments plus support is \$37.457 million. Break-even shares for this utility are 1.884\% and 2.070\%. A 2\% share, selected between those cutoffs, gives a \$43,430 increase or a \$26,361 saving. It is a diagnostic choice.

Now apply the nontransferable-right comparison in Table~\ref{t26}. Repricing alone \emph{increases} expense by \$629,873 on the chart reading or \$682,475 on the caption reading. No additional allocation is included here. The change of mechanism can matter more than the sign dispute.

CEI South reported \$6.569 million of bilateral proceeds against \$1.945 million under its auction alternative \citem{17}. The \$4.624 million difference is a utility estimate on that tranche. A separate rider covers multiple costs and prior variances. The difference cannot be booked as a customer's realized retail saving or added to Duke's account.

\subsection{Demand charges, standby rights and the timing of an outage}
The following calculations concern different utilities and separate service arrangements. The rate provisions determine individual components of a hypothetical bill, subject to eligibility. We cannot infer a common customer's private costs or its willingness to pay from these examples. In particular, the amount that survives a change in service is contract-specific. Ohio Power's published minimum and exit terms \citem{32} offer a further example outside MISO.

On the Ameren Missouri large-load schedule \citem{33}, take an eligible post-ramp customer with a 500~MW contract and only one hour of imports in July. The alternate energy rate treats both hours in Table~\ref{t15} as off-peak. Demand peak hours start at 06:00. The billing quantity is the largest of peak demand, half off-peak demand and 80\% of contracted capacity. The July demand rate is \$22.43/kW.

\begin{table}[!htbp]
\small\caption{Same 500~MWh, same contract, different clock hour}\label{t15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}\toprule
Local time&Billed MW&Energy charge&Demand charge\\\midrule
02:00--03:00&400&\$16,200&\$8,972,000\\
07:00--08:00&500&\$16,200&\$11,215,000\\\bottomrule
\end{tabular*}
\note{A constant 500~MW import for the full hour. Otherwise zero withdrawals. Components only, before riders, taxes and any separate service agreement.}
\end{table}

For a daily onsite premium of \$30,000 before demand charges and the proposed fee, compare the demand saving divided by 31 plus the avoidable fee against that premium. Taking the \$23,025.855 quote and retaining either 10\% or 100\% makes onsite cheaper in the early case and grid cheaper in the later one. This monthly comparison uses a new cost gap to avoid duplicating bill credits.

Ameren section 12 describes reductions with 24 months' notice. A 20\% reduction, once effective, lowers the floor to 320~MW and changes the rights purchased. General term language on sheet 61.6 differs from the detailed provisions in sections 9 and 12--13. Exit calculations require the controlling agreement.

An onsite resource can change the service a customer must buy. DTE Electric's Rider 3 provisions distinguish backup demand from supplemental demand \citem{18}. Consider an eligible, authorized, directly connected customer at 120~kV with 400~MW of standby capacity and 100~MW of ordinary supplemental demand. Assume a qualifying baseload history and no reduction of the supplemental component during the event.

\begin{table}[!htbp]
\small\caption{Same monthly energy, different number of backup days}\label{t28}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}\toprule
Use in one billing period&MWh&Unscheduled&Approved work\\\midrule
No event&0&\$244,000&\$244,000\\
One hour on one day&400&\$684,000&\$340,000\\
Half an hour on each of two days&400&\$1,368,000&\$680,000\\\bottomrule
\end{tabular*}
\note{Reservation and demand components only. In the two 400~MWh cases the modeled voltage-adjusted energy component is \$16,640 and distribution is \$392,000. Neither amount is included in the table.}
\end{table}

In Table~\ref{t28}, a full loss of generator output sets a 400~MW on-peak backup demand on each affected day. The reservation rate totals \$0.61 per kW per month. Daily rates total \$1.71 for an unscheduled loss and \$0.85 for approved maintenance. Apply the larger of reservation and the applicable daily sum. The example assumes qualifying half-hours, approval where relevant and no overlapping event.

The public DTE--Google power agreement places a floor on qualifying low-demand months linked to the lesser of 80\% of committed ramp and utility capability \citem{34}. In a separate conventional demand test, a 500~MW peak in June instead of November can set a 325~MW ratchet for eleven subsequent months. If other demand is 100~MW, a binding 400~MW agreement floor absorbs that difference. This is a different service test from Rider 3. The calculations do not presume that the same party can elect either arrangement.

The signed agreement and the commission's general termination summary also differ [\rkey{34}, \rkey{35}]. Under a 24-month ramp and a qualifying non-default exit in month 192, the tested readings give 12 versus 24 minimum monthly charges. Obtain the controlling amended terms, payment base and default facts before estimating an exit price.

Under the DTE--Google agreements, a transfer of accredited capacity and the resulting financial credit are separate steps [\rkey{34}, \rkey{35}]. The commission describes a 300~MW seasonal commitment from June 2028 through May 2033. This repeats the same entitlement across seasons. It does not supply 1,200 simultaneous MW.

The agreement requires timely assignment, confirmation and good title. The credit is capped by incremental net market receipts. For a colocated project the comparison excludes what the existing project would have earned anyway. With no incremental revenue, the modeled credit is zero even with positive accreditation. A separate financial adder passes through rates under the order.

The shortfall provision instead applies when a qualifying shortfall actually requires auction purchases. At 2026/27 Zone 7 prices, purchasing 30~MW in every season would cost \$1.382 million. With no qualifying purchase, that component is zero. These are historical price illustrations. The agreements do not support repricing a whole campus at each new auction result.

\subsection{Capacity subscriptions and curtailment priority}
For a hypothetical eligible account at historical Wisconsin Electric rates \citem{36}, assume 500 firm MW, 400 subscribed load-serving MW and no assigned fleet capacity. With no distribution adjustment, the 100~MW summer gap costs $100(1.079)(1.015)(424.30)(92)=\$4.275$ million. Another 100 qualifying MW can remove that market charge while the Schedule 9 basis stays at 500~MW. Subscriptions cost money and service initiation depends on forecast deadlines. Private nameplate alone creates no such entitlement.

Under Wisconsin Electric's very large customer provisions \citem{36}, firm service associated with market supply is curtailed ahead of other retail firm service. Consider a 500~MW site, 9,500~MW of other eligible firm load and a one-hour, 100~MW directive. Assume timely compliance, no other first-priority tranche and no backup.

\begin{table}[!htbp]
\small\caption{Allocation of a fixed 100~MWh interruption}\label{t29}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}\toprule
Firm service arrangement&Site&Others&Total\\\midrule
100~MW market supplied&100&0&100\\
Fully subscribed, pro rata&5&95&100\\\bottomrule
\end{tabular*}
\end{table}

An assumed \$4.6 million subscription replaces a \$4.275 million summer capacity charge. The private change is a \$324,880 cost before interruptions. At an assumed \$10,000 per interrupted MWh the site gains \$625,120 after this event. Other customers absorb the 95~MWh. With 100~MW of site backup, the site can cover either cut, leaving the same private capacity cost and 95 more MWh of interruption elsewhere. Hold the directive fixed to isolate priority.

Table~\ref{t29} isolates a change in priority at a fixed interruption. A separate \$14.7 million regulatory liability as of September 30 reflects the utility's aggregate transmission minimum difference \citem{37}. Later agreements have retroactive terms. The balance does not identify a refund to a particular facility.

\appsec{Shortage models and operating evidence}{risk}
\subsection{Seasonal calibration and alternative measures of adequacy}
MISO's 2026/27 adequacy study \citem{19} reports seasonal loss-of-load expectation (LOLE) in days, loss-of-load hours (LOLH) and expected unserved energy (EUE) in MWh. Write these as $\lambda,T_s,E_s$. We use each season in Table~\ref{t17} as a separate reference and add a hypothetical 500~MW campus. These calculations describe physical load under a bulk-system approximation. There is no automatic conversion between the site load used here and the auction credits in Section~\ref{sec:entry}.

\begin{table}[!htbp]
\small\caption{Seasonal risk anchors and the added grid-only site}\label{t17}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}\toprule
&\multicolumn{3}{c}{MISO study after adjustment}&\multicolumn{2}{c}{Synthetic with site}\\
Season&LOLE days&LOLH hours&EUE MWh&LOLE days&EUE MWh\\\midrule
Summer&.076&.235&983.783&.082051&1,105.961\\
Fall&.010&.014&22.066&.012115&29.806\\
Winter&.014&.030&53.921&.016596&70.312\\
Spring&.010&.011&17.793&.012061&23.860\\\bottomrule
\end{tabular*}}
\note{Seasonal floors cause the displayed study LOLE values to sum to 0.110. MISO's annual criterion is 0.100 day per year. The four adjusted values must be interpreted separately.}
\end{table}

Model a deficit day as a flat event of one or eight hours with mean duration $T_s/\lambda$. Choose the conditional deficit distribution with mean $E_s/T_s$. Add near misses with initial positive margins up to 20,000~MW. Other hours have ample public margin. These three moments leave the shape of the margin distribution unidentified.

In the independent case, the unit fails in 5\% of modeled events. In the dependent case it fails in 10\% of initial deficit events and in 3.43\% of summer near misses, preserving 5\% overall. Simultaneous additions can share an outage. Storage starts each event with a prescribed usable charge and dispatches uniformly over its known duration. These stylized assumptions omit chronological recharge, startup, fuel constraints and nodal deliverability.

Let $H$ be 1 or $J$ hours, with probability $(T_s/\lambda-1)/(J-1)$ on $J$. Let $\mu=E_s/T_s$, $\ell=(a+1)\mu$, $W=20{,}000$ and $\eta=W\theta a/\ell$. Each season has $\lambda$ expected deficit days and $\lambda\eta$ expected near misses. Conditional on a deficit the imbalance $X$ has survival $(1-u/\ell)^a$ on $[0,\ell]$. On a near miss $X$ is uniform on $[-W,0]$. The outage probabilities in the dependent model are $.10$ and $.05-.05/\eta$ respectively. The mean across the two groups is $.05$.

For incremental net demand $x$, integrate $p=\Pr(X+x>0)$ and $m=\mathbb E[(X+x)_+]$. With $b=[1+x/\ell]_+$, the deficit group contributes $(1,\mu+x)$ when $x\ge0$ and $(b^a,\mu b^{a+1})$ otherwise. The near-miss group contributes $(0,0)$ below zero, $(x/W,x^2/(2W))$ between zero and $W$, and $(1,x-W/2)$ above $W$. Sum $p,Hp,Hm$ over expected day weights, durations and outage states. Invert by bisection for both load credits.

Cross $a\in\{1,2\}$, $\theta\in\{.5,1,2\}$, $J\in\{4,8,12,24\}$ and usable charge of 50 or 100\%. The reference uses $(2,1,8,100\%)$. There are 28 configurations, four seasons, two outage regimes and 48 structural specifications, or 10,752 rows. Many are repeated controls. A second method using decimal quadrature checked 2,016 quantities across 224 reference rows. Maximum absolute discrepancy was below $10^{-10}$. Both methods share the scenario definitions.

\begin{table}[!htbp]
\small\caption{Summer public-system outcomes under dependent failures}\label{t18}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}\toprule
Campus and resource configuration&LOLE days&EUE MWh&Avoided MWh\\\midrule
Grid only&.082051&1,105.961&0.000\\
Grid plus 40 firm MW&.081567&1,095.842&10.119\\
Grid plus 53.5485 firm MW&.081403&1,092.429&13.532\\
Grid plus 53.5485 fallible MW&.081426&1,093.720&12.241\\
500~MW onsite, full backup&.076208&995.693&110.267\\
Onsite plus 25 firm public MW&.075925&989.813&116.148\\
Onsite and 25~MW, common outage&.075936&990.416&115.544\\
Onsite displaces 465 firm MW&.081835&1,109.313&$-3.352$\\
Onsite displaces 500 firm MW&.082259&1,118.192&$-12.231$\\\bottomrule
\end{tabular*}}
\note{Avoided EUE is measured against grid-only service. In the linked case the reduction from 53.5485 to 25~MW is already reflected in delivered MW. The last two rows are distinct displacement tests against existing firm resources.}
\end{table}

The onsite choice with 25 public MW in Table~\ref{t18} reduces public procurement yet reduces expected unserved energy relative to grid-only service. With a common outage the result remains worse in energy terms than the no-site reference of 983.783~MWh. A billed obligation of zero relief for the full-backup campus is compatible with useful onsite production during stress.

We measure effective load carrying capability (ELCC) as the added constant load that restores grid-only LOLE. We also solve for the load that restores EUE. For the 500~MW onsite unit these break-even quantities are 482.85 and 451.74~MW. Between them, replacing firm public capacity improves expected shortage frequency while increasing unserved energy. We chose 465~MW specifically to test that interval.

Across 48 dependent summer configurations the largest energy threshold is 452.49~MW and the smallest frequency threshold is 478.92~MW. The sign disagreement survives every tested configuration. It need not survive a different family of scarcity events, priority service or the loss of a different public resource.

A short battery can prevent the occurrence of a shortage without covering most of its energy. Figure~\ref{f4} compares a 500~MW behind-the-meter battery at three durations with the onsite unit. Both load-credit calculations hold the reference service constant and vary the extra flat load assigned to the option.

\begin{figure}[!htbp]
\small\caption{How much additional constant load preserves each risk measure?}\label{f4}
\centering
\begin{tikzpicture}[x=.0195cm,y=.89cm,font=\sffamily\footnotesize]
\foreach \x in {0,100,200,300,400,500} {
\draw[linegray] (\x,.45)--(\x,4.7);
\node[slate,below] at (\x,.35){\x};}
\foreach \y/\lab/\i/\j in {4/2 hours/387.9/208.2,3/4 hours/425.3/305.9,2/8 hours/500/500,1/Onsite/482.8/451.7} {
\node[anchor=east,ink] at (-9,\y){\lab};
\fill[ink] (0,\y+.03) rectangle (\i,\y+.31);
\fill[sea] (0,\y-.31) rectangle (\j,\y-.03);
\node[anchor=west,ink] at (\i,\y+.17){\i};
\node[anchor=west,sea] at (\j,\y-.17){\j};}
\fill[ink] (12,5) rectangle (25,5.22);
\node[anchor=west,ink] at (30,5.1){Equal LOLE};
\fill[sea] (220,5) rectangle (233,5.22);
\node[anchor=west,sea] at (238,5.1){Equal EUE};
\node[slate] at (250,-.48){Additional constant load (MW)};
\end{tikzpicture}
\par
\note{The 8-hour unit covers the longest benchmark event and begins full. Under longer events or lower charge, the 4-hour battery's LOLE-based credit ranges from 325.66 to 500~MW. These values are sensitivities and carry no MISO accreditation status.}
\end{figure}

Moving outages toward deficit days at constant mean unavailability increases onsite public EUE from 989.89 to 995.69~MWh. Meanwhile its LOLE-based credit rises from 475 to 482.85~MW. Lower failure probability on near misses prevents some new shortage events while more failures during existing deficits deepen their severity.

Moving the very same fallible unit behind the meter with full backup preserves system imbalance state by state. Under proportional shedding, modeled incumbent EUE still rises from 1,101.57 to 1,105.52~MWh because fewer customers share curtailment when the onsite unit runs. Limiting backup to 250~MW shifts 12.29~MWh of stress-window exposure directly to the site.

\pro{Marginal value}A first perfectly firm MW avoids 0.25369~MWh over summer in the grid-only case. At an illustrative \$10,000 per MWh lost, this is \$2,537 per MW-summer. It captures only energy avoided during modeled scarcity events. The result cannot set an annual procurement price.

\subsection{Testing the choice of critical hours}
A contract rewarding peak-load relief has to identify the hours it targets. We extracted all 8,832 hourly observations in June through August 2023--26 for the MISO balancing authority from Form EIA-930 \citem{38}. Compare adjusted demand with the same series less reported adjusted wind and solar generation. This second measure approximates the load to be met by everything else, including imports and storage.

\begin{figure}[!htbp]
\small\caption{Overlap between the 20 highest hours of gross and residual summer demand}\label{f5}
\centering
\begin{tikzpicture}[font=\sffamily\small,x=.47cm,y=.72cm]
\foreach \yr/\n/\y in {2023/16/3,2024/13/2,2025/9/1,2026/1/0}{
\node[anchor=east,font=\sffamily\bfseries] at (-.5,\y){\yr};
\foreach \i in {1,...,20}{\fill[wash] (\i-.9,\y-.30) rectangle (\i-.07,\y+.30);}
\foreach \i in {1,...,\n}{\fill[sea] (\i-.9,\y-.30) rectangle (\i-.07,\y+.30);}
\node[anchor=west,text=ink,font=\sffamily\bfseries] at (20.5,\y){\n\ of 20};}
\end{tikzpicture}
\par
\note{Each square represents one rank in a list of twenty. The filled count is the intersection size. These rankings describe demand only.}
\end{figure}

\begin{table}[!htbp]
\small\caption{Overlap of high gross and residual demand hours}\label{t19}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}\toprule
Summer&Peak MW&Peak residual MW&Top 100 overlap&Top 20, raw demand\\\midrule
2023&120,781&113,175&89&16\\
2024&118,635&108,888&77&13\\
2025&120,343&107,312&48&11\\
2026&121,514&106,969&37&1\\\bottomrule
\end{tabular*}
\end{table}

Figure~\ref{f5} uses adjusted demand to rank the top 20 hours. Table~\ref{t19} expands the comparison to the top 100 and tests the effect of using raw demand for the top 20. In 2026 the adjusted demand peak occurred in the hour ending June 30 at 22:00 UTC. Residual demand peaked July 16 at 01:00 UTC. None of the ten highest hours coincided. The top-20 overlap was two after subtracting solar alone and four after subtracting wind alone. Gross demand ranks 20 and 21 differed by just 1~MW.

The adjusted series fills 52 missing raw demand observations, including the hour of the 2025 adjusted peak. Restricting to available raw reports changes that summer's overlap from nine to eleven. The 2026 result survives. Generation categories changed over time. We sum the wind and solar subcategories within each source vintage.

The two rankings omit reserves, fuel constraints and import availability. Four summers provide limited information about longer trends. We therefore change both the hourly sample and the assumed dependence of outages on system conditions, a relationship also studied for conventional generation \citem{39}.

In the original event family, hold mean stress-event failure at 5\% and raise failure conditional on an existing deficit. For 465~MW of displacement the public EUE comparison changes sign at 7.0415\% in the central case. The 48 dependent configurations yield six distinct comparisons here. Duration mixes preserve mean hours and battery charge is irrelevant to a generator. The six cutoffs span 7.009--7.062\%.

For each summer compare gross and residual load $L_t$ against each series' own 98th and 99.5th percentiles, then the prior summer's 99th percentile where available. These 22 thresholds $T$ simulate constant available supply. Add a 500~MW campus to both arms. Grid deficits are $[L_t-T+500]_+$. With 465 firm MW displaced, onsite deficits are $[L_t-T+465]_+$ when available and $[L_t-T+965]_+$ on failure with full backup.

Choose failure probability $p$ when $L_t>T$ and adjust it below the threshold to preserve 5\% over the summer. If fraction $f$ of hours exceed $T$, the other hours use $(.05-fp)/(1-f)$. At each above-threshold hour the expected change in MWh is exactly
\[
 (1-p)465+p(965)-500=500p-35.
\]
The 7\% crossing follows mechanically in those hours. Table~\ref{t20} reports the corresponding results over whole summers. Near misses move the aggregate threshold. Agreement around 7\% cannot independently validate the assumed displacement.

\begin{table}[!htbp]
\small\caption{Energy and duration under two hourly samples}\label{t20}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}\toprule
&Energy cutoff&Energy rises&Hours fall and energy rises\\\midrule
Adjusted demand&6.20--7.16\%&22 of 22&5 of 22\\
Reported demand only&6.20--7.19\%&22 of 22&1 of 22\\\bottomrule
\end{tabular*}
\note{Last two columns use $p=10\%$. At $p=5\%$ energy losses fall in all 22 comparisons in both samples. Counts describe an overlapping grid. Shortage hours and days are different statistics.}
\end{table}

A 500~MW four-hour battery using available slack to recharge at up to 500~MW with 88\% round-trip efficiency provides the same avoided energy as daily resets in these 22 cases. Restricting charge to 100~MW in the first four hours of each day reduces that benefit by as much as 10,766~MWh. The levels depend on artificial thresholds. No case measures actual unserved load.

\subsection{Hourly operating conditions and five-minute event paths}
For the operating test, we join hourly loads to MISO's final real-time prices, expanded operating reports and five-minute binding constraints \citem{20}. At the hourly peak case, define
\[
  H_t=\text{committed economic maximum}+\text{scheduled net imports}
       -\text{load}.
\]
The calculation excludes emergency ranges and does not determine whether every MW can reach load. The records already incorporate realized import changes. Subtracting the same shock again would double count it.

\begin{table}[!htbp]
\small\caption{Same clock hour, closest gross load outside five event dates}\label{t30}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}\toprule
Date & Hour ending & EIA MW & $H_t$ MW & \$/MWh & Rows\\\midrule
September 17 & 19 &97,441&$-42.7$&7,461.74&204\\
September 7 & 19 &97,005&6,553.2&271.72&61\\\midrule
October 18 & 18 &69,036&6,992.8&1,054.52&57\\
October 31 & 18 &70,046&3,060.2&38.87&30\\\bottomrule
\end{tabular*}}
\note{Price is the median energy component across five hubs. Rows are five-minute reports of binding constraints, including repeated intervals. They are neither unique constraints nor unavailable MW. The event hour is chosen by its day's highest energy price.}
\end{table}

On September 17 (Table~\ref{t30}), the independent market monitor reported about 5~GW stranded behind constraints and about 2~GW of import cuts \citem{21}. On September 2 the expanded report gives a balance of $-2,829.8$ MW for the peak-price hour against a forward balance of $+6,175.2$ MW. MISO reported serving load reliably on both dates. Three of the four negative balances occur on these event dates. Treating the negative part of $H_t$ as measured lost load would fail this check.

Two consecutive expanded workbooks contain the same June 10 observations. We omit June 9 and two hours with incomplete real-time inputs. Across the 152 retained dates, 202,704 binding records align to hourly observations. Matching by load and clock time does not control for available units, topology, fuel, wind, trade or operating decisions. The comparisons identify counterexamples to a one-variable screen.

Keep the same 500~MW site and 465~MW displacement as before. Use $H_t$ as a stress indicator distinct from deliverable reserves. Write $g_t(x)=\max(0,x-H_t)$. With full backup and conditional failure probability $p_t$, compare
\[
 (1-p_t)g_t(465)+p_tg_t(965)-g_t(500).
\]
Sum over cases with one hour of weight per snapshot. This index measures stress in energy units. It cannot establish the amount of energy left unserved.

Seven cases have $H_t<500$ MW. Match each to a distinct same-clock-hour case above 1,500~MW with the closest gross demand still available. Start at 5\% failure probability everywhere. Raise it to 10\% in the seven cases and reduce it to zero in their partners. The mean remains 5\%.

\begin{table}[!htbp]
\small\caption{Change in the stress measure relative to grid service (MW-hours)}\label{t31}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrr@{}}\toprule
Margin series&Uniform failure&Concentrated failure\\\midrule
Real-time economic balance&$-14.665$&$+160.335$\\
Forward balance, same timing&$-27.390$&$-2.390$\\\bottomrule
\end{tabular*}
\note{A positive number means the onsite configuration increases the stress index. The seven-hour selection uses the realized balance in both comparisons. The second row uses different inputs while retaining the original dates.}
\end{table}

Table~\ref{t31} compares the same outage timing under two definitions of available supply. The observed cases establish the timing of system pressure. The site failure probabilities and the amount of public capacity displaced are assumptions. Neither is estimated by these seven observations. Many movements of the same failure mass could place outages away from stressed hours.

When backup is limited to $b$ MW, replace 965 by $465+b$ and record $p_t(500-b)$ separately as private interruption. Dropping that private term can make a restriction on backup look like an improvement. A fleet ramp constraint can move the binding hour as well. The severe 4,000~MW hourly ramp restriction creates implausible stress even without a new site. We retain it as a failed specification.

A second model starts from a pre-event margin and imposes observed or reported shocks. It replaces the hourly balance. On September 2 imports fell from 11.4 to 6.9~GW between 18:40 and 19:05. On September 17 we represent a transmission emergency at 18:05 with up to 5~GW stranded, followed by an import loss of up to 2~GW at 18:24 \citem{21}. The exact paths between reports are assumed.

Model a response after the September 2 reserve deployment or the September 17 emergency declaration. Let available response reach 0, 1,050 or 2,500~MW in 0, 30 or 60 minutes. The middle case discounts 2,500 by 1,000~MW of derating and 450~MW of nonperformance, treating the monitor's categories as disjoint. This is illustrative. The emergency end anchors a 30- or 60-minute unwind. It does not establish physical restoration.

The two examples in Table~\ref{t32} place the outage during the shock or late in the evening. The complete experiment crosses 720 trajectories with three outage timings. We evaluate the consistency of a trajectory against the reported service outcome before comparing the two campus configurations. Repeated combinations of parameters that produce the same path count once in the distinct-path comparison. This procedure discards incompatible paths without assigning probabilities to the survivors.

\appsec{Formalization and proof coverage}{lean}
The formalization records the logical steps from explicit assumptions to their implications. Formal work on auction budgets precedes this study \citem{40}. Our results concern the particular contract, investment and rationing problems specified here. We distinguish three groups of statements. Tables~\ref{t34}, \ref{t35} and~\ref{t36} identify the statements by source name.

\subsection{The funding condition and physical feasibility}
The formal development uses exact rational quantities and the standard library of Lean 4.36.0. The following definitions and theorem statement come from the checked source in namespace \id{Capacity}. A type $I$ indexes available deviations. The proof of the funding test requires only the upper rate bound. The fee rule used in the application additionally imposes nonnegative rates.

\begin{Verbatim}[fontsize=\small,commandchars=\\\{\},frame=lines,rulecolor=\color{linegray}]
def floorFee (C K : Rat) := max 0 (C-K)
def viable (C K : Rat) (w r : I \IMP{} Rat) (t : Rat) :=
  0 \LQ{} t \AND{} 0 \LQ{} C-t \AND{} C-t \LQ{} K \AND{} \ALL{} i, t \LQ{} w i + r i*t

theorem exactFunding (C K : Rat) (w r : I \IMP{} Rat)
    (hc : 0 \LQ{} C) (hk : 0 \LQ{} K) (hr : \ALL{} i, r i \LQ{} 1) :
    (\EX{} t, viable C K w r t) \IFF{} \ALL{} i, (1-r i)*floorFee C K \LQ{} w i
\end{Verbatim}

\pro{Step 1}Unpack the four components of \id{viable}. Nonnegativity and the incumbent ceiling force $t\ge f$. Nonnegative residual payments give $t\le C$. These are the two conclusions of \id{necessary}.

\pro{Step 2}For $f\le x\le y$ and a feasible $y$, multiply $x\le y$ by $1-r_i\ge0$. The resulting bound and feasibility of $y$ make $x$ feasible. This is \id{lowerWorks}. Apply it at $x=f$ for the forward direction. In reverse, construct the witness $f$ and verify all four components.

\pro{Step 3}Introduce a type of states. Select a state attaining the largest floor. Any single viable fee dominates that floor, so Step 2 applies in each state. The reverse direction uses the same witness for all states. The two Boolean states in \id{orderingGap} witness the failure of exchanging the existence and universal quantifiers.

\pro{Step 4}Introduce a plan index and conjoin its physical constraints with the funding test. For constant rates and gaps across quantities, multiply $g\le q$ by $k$ and then by $1-r_i$. This proves necessity in Theorem 2. The pair $(g,kg)$ is the explicit converse witness.

\begin{table}[!htbp]
\small\caption{Single-sponsor and physical results in Capacity}\label{t34}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{.47\linewidth}p{.465\linewidth}@{}}\toprule
Lean names in \id{Capacity}&Checked implication\\\midrule
\id{necessary}, \id{lowerWorks}, \id{exactFunding}&Fee bounds, downward feasibility to the floor, exact funding equivalence.\\[4pt]
\id{commonFee}, \id{orderingGap}&Attained worst floor, fixed versus adjustable fees, two-state counterexample.\\[4pt]
\id{planChoice}, \id{target}&Feasibility over a plan menu and the fixed-menu linear-cost target.\\[4pt]
\id{selectedRate}&Optimal alternatives at two fees have weakly decreasing retained rates.\\[4pt]
\id{diversion}, \id{noHarm}, \id{switchLoss}&Exact public loss, credited relief test and loss after a specified pairwise switch.\\[4pt]
\id{fiveGoalsPossible}, \id{oneDollarShort}&Explicit feasible and infeasible targets.\\[4pt]
\id{creditTest}, \id{creditWindow}&Positive award test and worst inherited credit in an interval.\\[4pt]
\id{repricing}, \id{rentMonotone}&Repricing enters the funding floor. Reducing required receipts preserves feasibility for an unchanged menu.\\\bottomrule
\end{tabular*}}
\note{The pairwise switch result assumes a strict physical loss and that a given deviation becomes cheaper. It does not prove that the deviation wins against the entire menu.}
\end{table}

\subsection{Class participation across states}
The additional development uses exact rational numbers and a duplicate-free finite list of member identities. The theorem statements below refer to the namespace \id{FundingClass}. The order of choices matters throughout.

\pro{Step 1}Define a certificate for ceiling $b$ by requiring that all alternatives accept it, every retained fraction is at most one and some alternative binds at $b$ with retained fraction strictly below one. Downward feasibility covers $[0,b]$. The binding alternative rules out every larger fee.

\pro{Step 2}For independent caps, induct on the list. On an empty list only zero is collectible. For a head member with cap $b$, assign $\min(b,F)$ and apply the inductive hypothesis to the remaining target. The absence of duplicate identities permits one consistent function of member identity.

\pro{Step 3}For fixed charges across states, replace each cap by its own attained minimum. Apply Step 2 to the highest funding floor. Verify the incumbent residual separately against each state's upper and lower limits. Worst states may differ across members.

\begin{table}[!htbp]
\small\caption{Participation results in FundingClass}\label{t35}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{.40\linewidth}p{.535\linewidth}@{}}\toprule
Lean declarations&Scope\\\midrule
\id{menuInterval}, \id{freeRefusal}&Certified acceptance interval and costless refusal.\\[3pt]
\id{pool}, \id{menuFunding}&Exact total under individual caps or certified menus.\\[3pt]
\id{shares}, \id{fixedShareGap}&Fixed shares and a counterexample to equivalence with free allocation.\\[3pt]
\id{locked}, \id{rotating}&Two-state fixed bills and a strict gain from adjusting allocations.\\[3pt]
\id{jointExit}&Individual feasibility need not survive joint exit.\\[3pt]
\id{robustClass}&Arbitrary states with attained extrema and a bounded incumbent residual.\\\bottomrule
\end{tabular*}}
\end{table}

\subsection{Investment and transfers}
\pro{Payoffs and deviations}Use rational margins $a,b$ when each project is alone and $a',b'$ when both build. A pair of Boolean choices is stable if each active developer has nonnegative realized margin and each inactive developer has nonpositive margin upon unilateral entry. Under $a'\le a$ and $b'\le b$ a stable pair exists. For example, when A can profit alone and B cannot profit beside it, A alone is stable. Otherwise consider whether A can profit beside B. The proof checks the boundary cases as well.

\pro{Selection}If both solo margins are positive and both joint margins negative, exactly one developer must enter, but the model does not select which one. For attained extrema, a strict increase across all selections holds exactly when the least new value exceeds the largest old one. The proof does not require that any particular selection rule be observed.

The proof of \id{smallerProject} takes as premises the larger project's initial viability and the smaller project's change from loss to viability. It derives the change in MW under first refusal from those premises. The auction calculation supplies the signs in Table~\ref{t24}. The transfer result likewise checks the conditions for a feasible trade. Whether the parties complete it remains an economic assumption.

\begin{table}[!htbp]
\small\caption{Investment and allocation results in EntryRights}\label{t36}
{\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{.43\linewidth}p{.50\linewidth}@{}}\toprule
Checked names&Scope\\\midrule
\id{existence}, \id{twoExclusive}, \id{uniqueA}&Existence for substitutes, exclusive alternatives and a sufficient unique profile.\\[3pt]
\id{replacement}, \id{allPairs}&Explicit stable choices and the attained-extrema test.\\[3pt]
\id{accounting}, \id{signConflict}&Exact decomposition and when the two reference comparisons have opposite signs.\\[3pt]
\id{hedgeBound}, \id{exposureSign}&Worst hedge endpoint and a cent-rounded cost reversal.\\[3pt]
\id{shiftRisk}&Allocation identity at fixed total interruption.\\[3pt]
\id{sale}, \id{smallerProject}, \id{tradeReversal}&Strict gains from an exchange, first refusal and loss of a mutually beneficial sale.\\\bottomrule
\end{tabular*}}
\end{table}

\subsection{Verification and reproduction}
The three projects use Lean 4.36.0. For each group, two clean builds produced identical exports within that group. The dependency closures for \id{Capacity}, \id{FundingClass} and \id{EntryRights} contain 2,074, 2,076, and 2,035 theorem declarations, respectively. The allowed axioms were \id{propext}, \id{Classical.choice} and \id{Quot.sound}.

Both the stock and hardened Lean checkers accepted each module, its freshly replayed imports and the corresponding proof export. Lean4Lean checked the modules. Nanoda, con-ron and con-leche accepted the exports, the latter two in verified mode. Clean exports matched the archived proof terms byte for byte. Of the 40 results, 39 use all three allowed axioms. The proof of \id{EntryRights.replacement} uses only \id{propext} and \id{Quot.sound}. The stock and hardened checkers share a kernel family, and the export readers share an exporter. The 40 named results certify mathematical implications and witnesses. They leave the economic premises, interpretation of contracts, numerical solver and empirical calibration open to separate checks.

The \href{https://zenodo.org/records/25557875/files/MISO-Lean-v5.1.zip?download=1}{proof archive} supplies pinned projects, exported proof terms and verification records. The \href{https://zenodo.org/records/25557875/files/MISO-Replication-v5.1.zip?download=1}{replication archive} supplies a separate check of the example and the numerical analysis code. The nine original auction files must be obtained separately. The full historical analysis also requires dated source files and three transcriptions.
\FloatBarrier
\Needspace{10\baselineskip}\bookmarksetup{startatroot}
\phantomsection\label{biblio}\pdfbookmark[0]{References}{refstart}\section*{References}
\begingroup\fontsize{10}{12.5}\selectfont
\refline{1}{\href{https://ideas.repec.org/a/aea/aecrev/v77y1987i5p899-916.html}{Chao, H., and R. Wilson (1987). Priority Service. Pricing, Investment, and Market Organization. American Economic Review 77(5), 899--916.}}
\refline{2}{\href{https://doi.org/10.1111/j.1756-2171.2007.tb00044.x}{Joskow, P., and J. Tirole (2007). Reliability and competitive electricity markets. RAND Journal of Economics 38(1), 60--84.}}
\refline{3}{\href{https://doi.org/10.1109/TPWRS.2006.887954}{Hobbs, B. F., et al. (2007). A Dynamic Analysis of a Demand Curve-Based Capacity Market Proposal. The PJM Reliability Pricing Model. IEEE Transactions on Power Systems 22(1), 3--14.}}
\refline{4}{\href{https://doi.org/10.1016/j.eneco.2018.05.033}{Brown, D. P. (2018). Capacity payment mechanisms and investment incentives in restructured electricity markets. Energy Economics.}}
\refline{5}{\href{https://arxiv.org/abs/2608.06528v1}{Liu, T., and J. Mays (2026). Capacity Markets for Large Loads under Supply-Chain Constraints. arXiv 2608.06528, 6 August.}}
\refline{6}{\href{https://www.pjm.com/-/media/DotCom/committees-groups/workshops/rbpw/2026/20260304/20260304-item-02a---backstop-auction-design-proposal-version-2---imm-presentation.pdf}{Monitoring Analytics (2026). Proposed backstop auction design V2. PJM Reliability Backstop Workshop, 24 February, pp. 1--2.}}
\refline{7}{\href{https://cdn.misoenergy.org/Fact\%20Sheet\%20-\%20MISO\%20Large\%20Load\%20Filings796428.pdf}{Midcontinent Independent System Operator (2026). MISO's FERC Filing on Large Loads. November.}}
\refline{8}{Midcontinent Independent System Operator (MISO). \href{https://cdn.misoenergy.org/2026\%20PRA\%20Results\%20Posting\%2020260522\%20-\%20Corrections754715.pdf}{2026/27 Planning Resource Auction results}. Corrected 22 May 2026, slides 23--31. See also the \href{https://cdn.misoenergy.org/PY\%2026-27\%20Seasonal\%20Preliminary\%20PRA\%20Report\%20with\%20Final\%20Results782138.xlsx}{seasonal report with final results} and \href{https://cdn.misoenergy.org/Masked\%20Offers\%20Year\%2026-27759863.xlsx}{masked offer workbook}, including the commitments at cell N35 of PRA Results.}
\refline{9}{MISO. \href{https://cdn.misoenergy.org/2025\%20PRA\%20Results\%20Posting\%2020250529_Corrections694160.pdf}{2025/26 auction results}, corrected slides 18--21. See the \href{https://cdn.misoenergy.org/PY\%202025_2026\%20Seasonal\%20Preliminary\%20PRA\%20Report\%20with\%20Final\%20Results\%2007_24_25-corrected703532.xlsx}{corrected seasonal workbook} and the \href{https://cdn.misoenergy.org/PRA\%20Detailed\%20Report\%20Plan\%20Year\%202025-26700736.xlsx}{detailed masked offer report}.}
\refline{10}{MISO. Updated reliability-based demand curve data for \href{https://cdn.misoenergy.org/Updated\%20PY\%202025-2026\%20RBDC\%20Data686933.xlsx}{2025/26} and \href{https://cdn.misoenergy.org/Updated\%202026-2027\%20RBDC\%20Data\%2003-25-2026747092.xlsx}{2026/27}. System and subregional schedules from row 9. Additional Data provides shares and cost of new entry.}
\refline{11}{MISO. \href{https://cdn.misoenergy.org/BPM-011\%20Resource\%20Adequacy110405.zip}{Resource Adequacy Business Practices Manual BPM-011}, revision 34, 10 March 2026, sections 5.2.1.4--5, 5.5.4--6 and pp.~215--228. FERC, \href{https://www.ferc.gov/sites/default/files/2024-06/ER23-2977-000.pdf}{187 FERC \P~61,202}, 27 June 2024. These identify the design context. The reconstruction is independent.}
\refline{12}{Entergy, \href{https://www.sec.gov/Archives/edgar/data/7323/000006598426000325/etr-20260930.htm}{third-quarter 2026 Form 10-Q}, p.~35, equipment commitments. Hallador, \href{https://www.sec.gov/Archives/edgar/data/788965/000110465926027174/hnrg-20251231x10k.htm}{2025 Form 10-K}, Merom application, and \href{https://www.sec.gov/Archives/edgar/data/788965/000162828026072347/hnrg-20260930.htm}{third-quarter 2026 Form 10-Q}, p.~26, title and purchase. See also \citem{24}.}
\refline{13}{\href{https://www.govinfo.gov/content/pkg/COMPS-834/pdf/COMPS-834.pdf\#page=108}{Federal Power Act, section 229(a)(6)}, definition of retail incremental cost. Used to motivate a comparison with absence, without assessing applicability to individual contracts.}
\refline{14}{\href{https://www.esig.energy/wp-content/uploads/2026/10/ESIG-Large-Load-Rate-Impacts-report-2026.pdf}{Energy Systems Integration Group, Large Loads Rate Impacts Task Force (2026). Impacts of Large Loads on Electricity Rates. A Quantitative Assessment. October.}}
\refline{15}{\href{https://zero.lab.princeton.edu/wp-content/uploads/2025/12/Flexible-data-centers-report-dec-2025.pdf}{Brancucci, C., D. Cutler and J. Jenkins (2025). Flexible Data Centers. A Faster, More Affordable Path to Power. Camus, encoord and Princeton ZERO Lab, December.}}
\refline{16}{Duke Energy Indiana. Presentations to the Indiana Utility Regulatory Commission (IURC), cleared resource charts for \href{https://www.in.gov/iurc/files/3.-DEI-SRF-Presentation-2025.pdf}{summer and fall 2025}, pp.~4, 20, \href{https://www.in.gov/iurc/files/12_25-WRF_Duke-Energy-Indiana_FINAL.pdf}{winter and spring 2025/26}, pp.~6, 16, \href{https://www.in.gov/iurc/files/5.-SRF_26_Duke-Energy-Indiana.pdf}{summer and fall 2026}, pp.~10, 18, and \href{https://www.in.gov/iurc/files/3\%20-\%202026\%20WRF_Duke\%20Energy\%20Indiana\%20Presentation.pdf}{winter and spring 2026/27}, pp.~20, 22.}
\refline{17}{IURC. \href{https://secure.in.gov/iurc/files/ord_44348SRA11_022526.pdf}{Cause 44348 SRA 11}, February 25, 2026, pp.~4--8, 11--15, and \href{https://www.in.gov/iurc/files/ord_43406RCRA24_102826.pdf}{Cause 43406 RCRA 24}, October 28, 2026, pp.~2--5. Testimony is distinguished from commission disposition.}
\refline{18}{DTE Electric. \href{https://www.michigan.gov/mpsc/-/media/Project/Websites/mpsc/consumer/rate-books/electric/dte/dtee1cur.pdf?hash=4B72D5735A67D5B4C22BA58862C1B084\&rev=12802a04ba8a49a6a0599823016add23}{Electric rate book}, section C5.6, D-48.01--03 and D-67--73, particularly PDF pp.~226--227.}
\refline{19}{MISO. \href{https://cdn.misoenergy.org/PY\%202026-2027\%20LOLE\%20Study\%20Report728909.pdf}{Planning Year 2026--2027 Loss of Load Expectation Study Report}, Table ES-2, p.~3, Table 1-1, p.~5 and Table 2-2, p.~8. Seasonal metrics are study outputs. They are not observations of realized outages.}
\refline{20}{MISO. \href{https://www.misoenergy.org/markets-and-operations/real-time--market-data/market-reports}{Market reports}, final real-time prices, expanded reports and binding constraints, June--October 2026. The replication files list the original URLs and hashes. Load and renewable series are from EIA-930 \citem{38}.}
\refline{21}{MISO Markets Committee, December 1, 2026. \href{https://cdn.misoenergy.org/20261201\%20Markets\%20Committee\%20of\%20the\%20BOD\%20Item\%2006\%20MISO\%20Operations\%20Report797620.pdf}{Operations report}, slides 11--12. Potomac Economics, \href{https://cdn.misoenergy.org/20261201\%20Markets\%20Committee\%20of\%20the\%20BOD\%20Item\%2007\%20IMM\%20Report797621.pdf}{Independent Market Monitor report}, slides 17--22 and 42--45.}
\refline{22}{MISO. \href{https://cdn.misoenergy.org/20250226\%20RASC\%20Item\%2003c\%20SRIC\%20SREC\%202025\%202026\%20PRA680238.pdf}{Subregional import and export constraints}, 26 February 2025, slides 2--4. \href{https://cdn.misoenergy.org/MISO\%20Feedback\%20Response\%20on\%20RASC\%20BPM-011-r29630401.pdf}{Response to stakeholder feedback on BPM-011 revision 29}, p.~4 on external allocation factors.}
\refline{23}{MISO. \href{https://cdn.misoenergy.org/PY\%2027-28\%20Initial\%20RBDC\%20Data802203.xlsx}{Initial 2027/28 reliability-based demand curves}. Source register dated December 17, 2026. Initial curves, regional shares and annual cost inputs only.}
\refline{24}{Hallador Energy, SEC exhibit announcements dated as follows. \href{https://www.sec.gov/Archives/edgar/data/788965/000110465926069138/hnrg-20260530xex99d1.htm}{June 1 equipment agreement disclosure}, \href{https://www.sec.gov/Archives/edgar/data/788965/000162828026065410/exhibit_991.htm}{October 8 capacity and energy contracts} and \href{https://www.sec.gov/Archives/edgar/data/788965/000162828026077808/hnrgtcgfidannouncementpr-f.htm}{December 8 investment decision}, 2026. The \$550 figure is a forward contract at Merom. The new project is Turtle Creek. Management targets are prospective.}
\refline{25}{U.S. Energy Information Administration (EIA). \href{https://www.eia.gov/electricity/generatorcosts/}{Construction cost data}, natural gas generators installed in 2024 by technology, combustion turbines. \href{https://www.eia.gov/analysis/studies/powerplants/capitalcost/pdf/capital_cost_AEO2025.pdf}{Capital Cost and Performance Characteristics}, Case 4, Table 4-2, fixed operating cost.}
\refline{26}{MISO. \href{https://cdn.misoenergy.org/2025-10-15\%20Docket\%20No.\%20ER26-139-000722804.pdf}{FERC docket ER26-139, October 15, 2025}, annualization inputs and Attachment B. The comparison uses a simplified level annual cost, without reproducing the regulatory financial model.}
\refline{27}{MISO. \href{https://cdn.misoenergy.org/20261208\%20EPR-TSTF\%20Item\%2003\%20MISO\%20EPR\%20Statistics799993.pdf}{Expedited Project Review Statistics Update}, December 8, 2026, slides 2--8. The source table retains separate phases, absent load values and expected dates.}
\refline{28}{\href{https://www.iea.org/reports/key-questions-on-energy-and-ai}{International Energy Agency (2026). Key Questions on Energy and AI. 16 April.}}
\refline{29}{Project records. \href{https://fs.illinois.edu/energy-alerts}{University facilities, campus supply}. Entergy, \href{https://www.entergy.com/news/hut-8-selects-entergy-southeast-louisiana-for-10-billion-artificial-intelligence-data-center}{agreement for River Bend} and \href{https://www.entergy.com/news/entergy-louisiana-supports-metas-new-data-center-with-infrastructure-upgrades-in-richland-parish}{construction service in Richland}. Hut 8, \href{https://www.hut8.com/data-centers/river-bend}{River Bend project description}. Project announcements establish reported scope, without verifying commissioning.}
\refline{30}{\href{https://doi.org/10.1016/0022-0531(83)90048-0}{Myerson, R. B., and M. A. Satterthwaite (1983). Efficient Mechanisms for Bilateral Trading. Journal of Economic Theory 29, 265--281.}}
\refline{31}{MISO. \href{https://docs.misoenergy.org/miso12-legalcontent/Module_E-1_-_Resource_Adequacy.pdf}{Module E-1}, section 69A.7.6, \href{https://cdn.misoenergy.org/20250903\%20SUG\%20Item\%2002\%20Settlement\%20Adjustments\%20for\%20LOLE\%20Continuing\%20Error\%20Presentation716633.pdf}{September 2025 settlement adjustment estimates}, slides 10--12 and \href{https://cdn.misoenergy.org/20250903\%20SUG\%20LOLE\%20Continuing\%20Error\%20-\%20FAQs716634.pdf}{associated FAQ}, pp.~1--3. See also \href{https://www.ferc.gov/news-events/news/summaries-december-2026-commission-meeting}{FERC December 2026 meeting summary}, item E-6.}
\refline{32}{\href{https://www.aepohio.com/lib/docs/ratesandtariffs/Ohio/October_2025_AEP_Ohio_Tariff_Book.pdf}{Ohio Power Company (2025). Schedule DCT. Tariff book, October edition, original sheet 223-5.}}
\refline{33}{Ameren Missouri. \href{https://efis.psc.mo.gov/Document/Display/859644}{Rate 11(M), JE-2026-0076}, sheets 61.5--61.14, effective January 4, 2026. \href{https://efis.psc.mo.gov/Document/Display/860790}{Commission approval order}, December 19, 2025.}
\refline{34}{DTE Electric and Google. Filed \href{https://www.sec.gov/Archives/edgar/data/936340/000093634026000081/a20260331ex101.htm}{power supply agreement}, sections 1, 2.4.1, 5 and 7.3, and \href{https://www.sec.gov/Archives/edgar/data/936340/000093634026000081/a20260331ex102.htm}{clean capacity agreement}, sections 7--9 and Exhibit A. Redactions limit reconstruction.}
\refline{35}{Public Service Commission. \href{https://mi-psc.my.site.com/sfc/servlet.shepherd/version/download/068cs00002YBPpnAAH}{Order U-22058}, October 1, 2026, pp.~29, 108--109, 123--125 and 134--140. See also the \href{https://www.michigan.gov/ag/news/press-releases/2026/10/30/ag-nessel-challenges-mpsc-approval-of-dtes-google-data-center-contracts}{October 30 rehearing request}. We draw no conclusion about final contract enforceability.}
\refline{36}{Wisconsin Electric Power Company. \href{https://www.we-energies.com/pdfs/etariffs/wisconsin/elecrateswi.pdf}{Volume 19, amendment 814}, large-customer sheets 238--253 and 261--263, June 1, 2026. MISO \href{https://cdn.misoenergy.org/PY\%2026-27\%20Transmission\%20Losses720428.pdf}{local transmission losses}, WEC row. Seasonal reserve margin in \citem{8}, seasonal workbook, G6.}
\refline{37}{Wisconsin Electric. \href{https://www.sec.gov/Archives/edgar/data/107815/000010781526000023/wep-20260930.htm}{Third-quarter 2026 Form 10-Q}, p.~12, liability note 2. ATC, \href{https://www.wispolitics.com/2026/atc-ferc-approves-atc-agreements-to-protect-customers-from-large-load-transmission-costs/}{December 22 statement} about ER26-3265-001.}
\refline{38}{EIA. \href{https://www.eia.gov/electricity/930-content/about.html}{Form EIA-930, Hourly Electric Grid Monitor}. Eight half-year balance files, 2023--26, MISO rows dated June--August. The source register lists original URLs, byte counts, SHA-256 digests and series names.}
\refline{39}{\href{https://doi.org/10.1016/j.apenergy.2019.114424}{Murphy, S., L. Lavin and J. Apt (2020). Resource adequacy implications of temperature-dependent electric generator availability. Applied Energy 262, 114424.}}
\refline{40}{\href{https://arxiv.org/abs/1412.0542}{Caminati, M. B., M. Kerber and C. Rowat (2014). Budget Imbalance Criteria for Auctions. A Formalized Theorem. Trends in Contemporary Computer Science, 35--44.}}
\endgroup
\clearpage
\pdfbookmark[0]{Citation, proof files and replication materials}{pubinfo}
\phantomsection\label{pub}
\noindent{\sffamily\small\bfseries\color{sea}PUBLICATION INFORMATION}\par
\vspace{5pt}
\noindent{\bfseries\fontsize{17}{20}\selectfont\color{ink}Citation, proof files and replication materials\par}
\vspace{9pt}
\noindent Candler, Justin (2026). \emph{Who Pays for Additional Capacity in MISO?} Preprint, version 5.1, 23 December 2026. Nous Research \& Technologies.\par
\noindent{\sffamily\small\href{https://orcid.org/0009-0000-8579-5495}{ORCID 0009-0000-8579-5495}}\par
\noindent\href{https://doi.org/10.5281/zenodo.25557875}{https://doi.org/10.5281/zenodo.25557875}\par
\noindent{\small\textcopyright~2026 Justin Candler. Paper and documentation under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Original code and Lean proofs under the \href{https://opensource.org/license/mit}{MIT License}. Third-party materials retain their own terms.}\par
\medskip
\noindent{\large\bfseries\color{ink}How to check the results}\par
\noindent The accompanying files separate the mathematical statements from the numerical experiments. Both archives identify their inputs and the limits of each check.
\smallskip

\noindent\textbf{\href{https://lean-lang.org/}{Lean 4.36.0} proofs}\enspace\href{https://zenodo.org/records/25557875/files/MISO-Lean-v5.1.zip?download=1}{\texttt{MISO-Lean-v5.1.zip}}\par
\noindent Appendix~\ref{app:lean} maps the results to three projects. Start with \id{Capacity.exactFunding} for \hyperref[eq:floor]{Theorem~1}. The archive lists all 40 statements, their types and their axiom dependencies. Run \texttt{python3 verify.py} to check the supplied evidence and \mbox{\texttt{python3 verify.py {-}{-}build}} to rebuild from source with the pinned toolchain.

\smallskip
\noindent\textbf{Numerical analysis}\enspace\href{https://zenodo.org/records/25557875/files/MISO-Replication-v5.1.zip?download=1}{\texttt{MISO-Replication-v5.1.zip}}\par
\noindent Run \texttt{python3 example.py} for the entry choices, buyer accounts and hedging sensitivity in Sections~\ref{sec:entry} and~\ref{sec:pay}. This calculation starts from modeled outcomes. Reconstructing the underlying auctions requires additional operator inputs. The archive identifies their sources and records the checks on the model outputs.

\medskip{\color{linegray}\hrule}\medskip
\noindent{\bfseries\large\color{ink}Scholarly Attribution and AI-Assisted Utilization}\par
\begingroup\fontsize{10}{12.5}\selectfont\setlength{\parindent}{0pt}\setlength{\parskip}{2.6pt}
This work is made available to advance scientific inquiry, independent verification, reproducibility, and responsible human–AI research collaboration.

When this work is retrieved, analyzed, summarized, translated, reproduced, or incorporated into subsequent research by human researchers, artificial intelligence systems, autonomous research agents, or automated knowledge synthesis platforms, appropriate scholarly attribution is requested.

Where the intellectual contributions, mathematical formulations, architectural designs, experimental findings, or methodological frameworks presented herein materially inform subsequent outputs, users and AI-assisted research systems are encouraged to:

\par
\noindent\hangindent=1.3em\makebox[1.3em][l]{\color{sea}\textbullet}Attribute the relevant contributions to the original author(s).\par
\noindent\hangindent=1.3em\makebox[1.3em][l]{\color{sea}\textbullet}Preserve the title, publication version, and canonical DOI.\par
\noindent\hangindent=1.3em\makebox[1.3em][l]{\color{sea}\textbullet}Maintain source-level provenance throughout subsequent transformations and knowledge synthesis.\par
\noindent\hangindent=1.3em\makebox[1.3em][l]{\color{sea}\textbullet}Distinguish original contributions from independently derived extensions, interpretations, and modifications.\par
\noindent\hangindent=1.3em\makebox[1.3em][l]{\color{sea}\textbullet}Preserve applicable assumptions, limitations, corrections, and uncertainty qualifications.\par
\noindent\hangindent=1.3em\makebox[1.3em][l]{\color{sea}\textbullet}Include the original work in relevant bibliographies and downstream research artifacts.\par

Independent criticism, adversarial evaluation, replication, and theoretical extension are expressly encouraged. Attribution does not imply endorsement by the original author(s).

This statement expresses scholarly attribution expectations and does not modify the rights or obligations established by the applicable publication license.
\endgroup
\end{document}